\documentclass[11pt,reqno]{amsart}

\usepackage[margin=1in]{geometry}
\usepackage[T1]{fontenc}
\usepackage{lmodern}
\usepackage{amsmath,amssymb,amsthm,mathtools}
\usepackage{booktabs,array}
\usepackage{enumitem}
\usepackage{tikz}
\usepackage[hidelinks]{hyperref}
\definecolor{ink}{HTML}{173958}
\definecolor{accent}{HTML}{00645F}

\theoremstyle{plain}
\newtheorem{theorem}{Theorem}[section]

\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{corollary}[theorem]{Corollary}

\theoremstyle{definition}
\newtheorem{definition}[theorem]{Definition}
\newtheorem{remark}[theorem]{Remark}

\newcommand{\R}{\mathbb{R}}
\newcommand{\N}{\mathbb{N}}
\newcommand{\F}{\mathbb{F}}
\newcommand{\calB}{\mathcal{B}}
\newcommand{\calP}{\mathcal{P}}
\newcommand{\calV}{\mathcal{V}}
\newcommand{\Kall}{K_{\mathrm{all}}}
\newcommand{\Kstar}{K_*}
\newcommand{\Kfin}{K_{\mathrm{fin}}}
\newcommand{\KLP}{K_{\mathrm{LP}}}

\title[Four-Variable Information Inequalities for the V\'amos Network]{The Power and Limits of Four-Variable Information Inequalities for the V\'amos Network}

\author{Justin Bronder}
\address{Corabo Inc., San Jose, CA, USA}
\email{bronder@corabo.com}
\date{January 2, 2027}

\begin{document}

\begin{abstract}
We improve the upper bound on the coding capacity of the V\'amos network $N_V$ from $19/21$ to $28/31$ using a four-variable non-Shannon information inequality. How much further could the same method go? In the standard eight-variable Shannon relaxation of $N_V$, we allow every universally valid homogeneous linear information inequality on any four groups of network variables, including overlapping groups, repeated labels, and common conditioning. We prove that a single inequality on one fixed grouping attains the same optimal rate bound as this entire collection, that the optimization at each rate reduces to two parameters, and that this optimal four-group bound is strictly greater than $22/25$. Reaching $22/25$ within this relaxation therefore requires an inequality involving at least five groups. Both the exact coding capacity and the optimal four-group bound remain open. We formalize the capacity bounds $5/6 \le C(N_V) \le 28/31 < 19/21$ in Lean~4.
\end{abstract}

\maketitle

\section{Introduction}
\label{sec:intro}

How much information can four sources send through a network if five receivers must each recover their requested messages without error? In the \emph{V\'amos network} $N_V$ introduced by Dougherty, Freiling, and Zeger~\cite{DFZ07}, four independent sources produce messages $a,b,c,d$ of $k$ symbols each over a finite alphabet $\alpha$ ($|\alpha| \ge 2$), and four bottleneck edges carry packets $w,x,y,z$ of $n$ symbols each. The rate is $k/n$, and the \emph{coding capacity} $C(N_V)$ is the supremum of achievable rates over all block lengths and finite alphabets.

The network $N_V$ is built from the V\'amos matroid, which violates Ingleton's inequality. Linear network codes must satisfy that inequality, which limits them to rate at most $5/6$; an explicit binary linear code sends five symbols per source using six symbols per edge and achieves $5/6$~\cite{DFZ07}. Could a nonlinear code do better?

One way to prove an upper bound on $C(N_V)$ is to write down the entropies that any code must produce. Pure Shannon inequalities permit normalized rate $1$. Adjoining the non-Shannon inequality of Zhang and Yeung~\cite{ZY98} lowers the upper bound to $10/11$~\cite{DFZ07}, and in 2011 Dougherty, Freiling, and Zeger~\cite[Theorem~13]{DFZ11} reached $19/21 \approx 0.904762$ by grouping the four sources $a,b,c,d$ and the four edge variables $w,x,y,z$ into four pairs,
\[
A = (c,y), \qquad B = (b,x), \qquad C = (d,z), \qquad D = (a,w),
\]
and treating each pair as a single random variable. That bound has stood for fifteen years. This suggests two natural questions.

\smallskip
\noindent\textbf{Can a stronger inequality on these four pairs improve the bound?}
Yes. A new four-variable non-Shannon inequality derived from a four-step pair-clone copy construction lowers the capacity upper bound to $28/31 \approx 0.903226$, a strict improvement of $1/651$ (Section~\ref{sec:upper}). Together with the classical $5/6$ binary linear code, we formalize the full interval $5/6 \le C(N_V) \le 28/31 < 19/21$ from first principles in Lean~4.37.1.

\smallskip
\noindent\textbf{How much could we gain by trying every four-variable inequality and every grouping?}
The gain of $1/651$ makes this second question urgent. Writing $\Kstar$ for the best upper bound obtainable from all universally valid four-variable homogeneous linear information inequalities across all groupings in the eight-variable Shannon relaxation, we prove two complementary facts: a single inequality on the original four pairs $(A,B,C,D)$ already attains $\Kstar$ (Sections~\ref{sec:square}--\ref{sec:all-views}), and yet $\Kstar$ is strictly greater than $22/25 = 0.88$ (Section~\ref{sec:obstruction}).

\begin{figure}[htbp]
\centering
\begin{tikzpicture}[x=0.96cm,y=0.64cm,font=\small]
\draw[black!35,densely dashed] (0,-0.33)--(0,1.68) (6.67692,-0.33)--(6.67692,1.68) (10,-0.33)--(10,1.68);
\node[left,ink] at (-0.25,1.27) {Capacity $C(N_V)$};
\node[left,accent] at (-0.25,0.25) {Best $4$-group bound $\Kstar$};
\draw[ink,line width=1.5pt] (0,1.27)--(10,1.27);
\fill[ink] (0,1.27) circle (2.3pt) (10,1.27) circle (2.3pt);
\draw[accent,line width=1.5pt] (6.67692,0.25)--(10,0.25);
\draw[accent,fill=white,line width=1pt] (6.67692,0.25) circle (2.5pt);
\fill[accent] (10,0.25) circle (2.3pt);
\node[below] at (0,-0.3) {$5/6$};
\node[below] at (6.67692,-0.3) {$22/25$};
\node[below] at (10,-0.3) {$28/31$};
\end{tikzpicture}
\caption{Two distinct intervals: the true coding capacity lies in $[5/6, 28/31]$, whereas the optimal four-group upper bound in the eight-variable Shannon relaxation lies in $(22/25, 28/31]$.}
\label{fig:intervals}
\end{figure}

The two intervals in Figure~\ref{fig:intervals} answer different questions. At a rate just above $22/25$, we construct a feasible eight-variable Shannon table that survives every four-group test and whose fifteen entries on $(A,B,C,D)$ are the exact entropies of four finite random variables. This gives no network code realizing all eight variables: the best known achievable rate remains $5/6$, and $22/25$ is an obstruction to four-group \emph{upper-bound proofs}, not a lower bound on $C(N_V)$. Relative to the known interval $[5/6, 28/31]$, the four-variable method leaves more than $(22/25 - 5/6)/(28/31 - 5/6) = 217/325 \approx 66.8\%$ of that interval inaccessible; this measures the reach of the proof method rather than the distance to the unknown true capacity.

\subsection{Why One Grouping Suffices}
\label{sec:why-one-grouping}

A group may contain any subset of the eight network variables $\{a,b,c,d,w,x,y,z\}$, allowing overlaps, repeats, or a common conditioning tuple. There are $256^4 \approx 4.3 \times 10^9$ ordered choices of the four groups, even before conditioning, and each is a potential way to sharpen the relaxation. Why do the original four pairs already capture everything?

The reason is geometric (Figure~\ref{fig:pyramid}). After normalizing edge capacity to $1$, fix a rate $\rho \in [5/6, 1]$. Two numbers record how far the first two pair entropies fall below their maximum permitted value $1+\rho$:
\[
s \;=\; 1 + \rho - H(c,y), \qquad t \;=\; 1 + \rho - H(b,x), \qquad 0 \le s,t \le 1-\rho.
\]
Whenever an eight-variable Shannon table passes a collection of valid tests on the original four pairs, we can replace it at the same rate $\rho$ by a canonical representative $Q(\rho, s, t)$ from this two-parameter square that still passes all of those tests (Theorem~\ref{thm:square}). Better still, every point on the square extends back to all eight variables as an explicit convex combination of five extreme network tables: four \emph{actual binary linear $(5,6)$-codes} $L_{00}, L_{10}, L_{01}, L_{11}$ forming the base at rate $5/6$, and the single rank-$4$ sparse paving V\'amos matroid table $V$ forming the apex at rate $1$.

\begin{figure}[htbp]
\centering
\begin{tikzpicture}[x=1cm,y=0.95cm,font=\small]
\coordinate (a) at (0,0);
\coordinate (b) at (4.6,0);
\coordinate (c) at (6.2,1.1);
\coordinate (d) at (1.6,1.1);
\coordinate (v) at (3.1,3.7);
\fill[ink!6] (a)--(b)--(c)--(d)--cycle;
\draw[ink,dashed] (a)--(d)--(c) (d)--(v);
\draw[ink] (a)--(b)--(c)--(v)--(a) (b)--(v);
\filldraw[fill=accent!14,draw=accent,line width=1pt] (1.24,1.48)--(4,1.48)--(4.96,2.14)--(2.2,2.14)--cycle;
\foreach \p in {a,b,c,d,v} \fill[ink] (\p) circle (1.9pt);
\node[below] at (a) {$L_{00}$};
\node[below] at (b) {$L_{10}$};
\node[below right,inner sep=2pt] at (c) {$L_{11}$};
\node[below,inner sep=3pt] at (d) {$L_{01}$};
\node[above] at (v) {$V$};
\draw[black!45] (3.3,3.7)--(6.8,3.7) (4.65,0)--(6.8,0);
\draw[accent] (4.5,1.8)--(6.8,1.8);
\node[right,ink] at (6.8,3.7) {V\'amos matroid table at rate $1$};
\node[right,accent] at (6.8,1.8) {Square at fixed rate $\rho$};
\node[right,ink] at (6.8,0) {Four binary linear codes at rate $5/6$};
\end{tikzpicture}
\caption{The five-table pyramid in $(\rho, s, t)$ coordinates. Every valid information inequality holds at all four code corners $L_{ij}$, so any inequality that cuts an interior mixture must fail at the apex $V$.}
\label{fig:pyramid}
\end{figure}

Every universally valid information inequality, of any arity and on any grouping, automatically holds at all four base corners $L_{ij}$ because each $L_{ij}$ comes from an actual code. Any inequality that excludes one of our pyramid mixtures must therefore be negative at the apex $V$. Six small perturbations of $V$, each explicitly representable over $\F_7^4$, force any such inequality to carry nonzero coefficients on all six pair unions $AB, AC, AD, BC, BD, CD$ (Theorem~\ref{thm:six-coeff}). A four-line covering count then shows that with only four input groups, the sole way to form all six pair unions is to choose $A, B, C, D$ themselves, up to order (Theorem~\ref{thm:all-views}). A separate duality and compactness argument shows that a single real-coefficient inequality on $(A,B,C,D)$ attains the optimal rate $\Kstar$, and that exact finite four-variable entropy vectors approach $\Kstar$ from below (Theorem~\ref{thm:duality}).

Table~\ref{tab:guide} provides a concise roadmap of the paper and the verification tier supporting each section. Exact software versions, Lean axioms, and replay commands are collected in Section~\ref{sec:repro}.

\begin{table}[htbp]
\centering
\caption{Guide to the paper's questions, answers, and verification tiers.}
\label{tab:guide}
\small
\begin{tabular}{@{} >{\raggedright\arraybackslash}p{0.11\textwidth} >{\raggedright\arraybackslash}p{0.49\textwidth} >{\raggedright\arraybackslash}p{0.31\textwidth} @{}}
\toprule
Section & Question & Evidence \\
\midrule
\S\ref{sec:upper} & How does the new four-variable inequality give $5/6 \le C(N_V) \le 28/31 < 19/21$? & Machine-checked Lean~4.37.1 proof and exact rational certificates \\
\S\S\ref{sec:square}--\ref{sec:all-views} & Why do two parameters, one grouping, and one inequality suffice ($\Kall = \Kstar = \min_F K(F) = \Kfin$)? & Analytic proofs with exact rational and $\F_7^4$ Python checks (not in Lean) \\
\S\ref{sec:obstruction} & Why must $\Kstar$ exceed $22/25$? & Explicit finite witnesses and rigorous rational-log bounds (not in Lean) \\
\S\ref{sec:search} & What happened when we searched five-group and ungrouped copies through $11$ variables? & $1{,}958$ controlled HiGHS LP runs (computational evidence) \\
\S\S\ref{sec:repro}--\ref{sec:open} & How are all checks replicated, and what remains open? & Portable scripts, Lean audit, and open problems \\
\bottomrule
\end{tabular}
\end{table}

\subsection{Related Work and Priority Boundaries}
\label{sec:related}

We divide prior work into four strands corresponding to our contributions.

\emph{V\'amos network capacity and non-Shannon catalogues.}
Dougherty, Freiling, and Zeger~\cite{DFZ07} introduced $N_V$, proved that pure Shannon inequalities give $1$, linear codes give $5/6$, and Zhang--Yeung~\cite{ZY98} gives $10/11$. In~\cite{DFZ11}, they systematized four-variable copy-lemma proofs, published $214$ non-Shannon inequalities, and proved $C(N_V) \le 19/21$ in Theorem~13. Csirmaz~\cite{Csirmaz13} compiled $435$ four-variable inequalities via multiobjective optimization, Mat\'u\v{s}~\cite{Matus07} proved infinite families of four-variable non-Shannon inequalities, Chang~\cite{Chang26} recently searched six-auxiliary copy programs for the symmetric Ingleton-score corner, and Eriksson~\cite{Eriksson26} obtained a new four-variable inequality for Sun--Jafar index coding (which yields $48/53 \approx 0.90566 > 19/21$ on $N_V$).

\emph{Two-slack analysis and linear rate regions on $N_V$.}
Dougherty, Freiling, and Zeger~\cite[eqs.~(108)--(123) and Lemma~14]{DFZ11} already tracked the two information slacks corresponding (under saturated edge entropies) to $I(c;y)$ and $I(b;x)$, and their rate-region paper~\cite[\S7 and Theorem~7.3]{DFZ14} combined orientations (reporting $158$ independent constraints) and built the two length-$2$ linear codes used as Blocks~1 and~2 in Lemma~\ref{lem:corner-codes}. What we add in Section~\ref{sec:square} is a simultaneous eight-variable network extension across the \emph{entire} two-parameter square backed by four actual binary linear codes, together with a cone-replacement reduction and minimax duality that handle arbitrary (even infinite) collections of valid grouped inequalities simultaneously.

\emph{Almost-entropic cones, sparse paving matroids, and bounded-arity barriers.}
Our ten-dimensional basis in Section~\ref{sec:square} restricts Mat\'u\v{s}--Csirmaz~\cite[eq.~(10)]{MatusCsirmaz16} (crediting Mat\'u\v{s}--Studen\'y~\cite[Lemma~6.1]{MatusStudeny95}), and our realization and duality proofs rely on Mat\'u\v{s}--Csirmaz~\cite[Theorems~1 and~4]{MatusCsirmaz16}, Chan--Grant~\cite[Proposition~3.2]{ChanGrant12}, and Csirmaz~\cite[Lemma~6 and Theorem~8]{Csirmaz25}. For the rate-$1$ table $V$, Nelson and van der Pol~\cite[Lemmas~2.2 and~3.1]{NelsonVanDerPol17} proved real representability of sparse paving matroids with at most four nonbases and classified their Ingleton violations; our explicit $\F_7^4$ representations in Section~\ref{sec:all-views} give a self-contained certificate against arbitrary valid linear inequalities. Limitations of bounded-arity information inequalities in secret sharing go back to Beimel--Orlov~\cite{BeimelOrlov11} and Mart\'{\i}n--Padr\'o--Yang~\cite{MartinPadroYang13}, with recent formalizations and simultaneous bounded-arity ceilings by Williamson~\cite{Williamson26} and Peng--Wu~\cite{PengWu26} (whose V\'amos calculations treat matroid access structures with a designated dealer rather than the eight-variable network with the nine DFZ dependencies). Li~\cite[Theorem~1.1]{Li26} constructs, for every $k \ge 4$, a polymatroid on $k$ labels that violates a valid $k$-variable information inequality although every conditioned table on fewer than $k$ unions of its labels is linear. Peng~\cite[Corollary~5.2]{Peng26} proves by a separation argument that a single unconditional information inequality certifies the optimal rate of secret sharing; Theorem~\ref{thm:duality} establishes the analogous property for four-group bounds on $N_V$.

\emph{Formalization infrastructure.}
Our Lean~4 finite-support entropy and conditional gluing library \texttt{VamosCapacity/FinDist.lean} adapts Tomasz Hoogendijk's Apache-2.0 formalization~\cite{Hoogendijk26}.

In a bounded search of OpenAlex citations to~\cite{DFZ07,DFZ11}, arXiv, Hexagon, GitHub, and the Capacity Atlas, last run on January~2, 2027, we found no earlier proof of the $28/31$ upper bound, or of the simultaneous square extension, all-groupings collapse, single-inequality attainment, and strict $22/25$ obstruction for $N_V$. We claim these results for this network only: limits on bounded-arity inequalities and certification by a single inequality were already known in the secret-sharing work cited above.

\section{The V\'amos Network and the Machine-Checked \texorpdfstring{$28/31$}{28/31} Upper Bound}
\label{sec:upper}

\subsection{Network Model, Coding Capacity, and the Eight-Variable Relaxation}
\label{sec:vamos-def}

Throughout, we reserve $k \in \N$ for message block length (so a code has rate $k/n$) and $\rho \in [5/6, 1]$ for the real normalized rate in the eight-variable Shannon relaxation.

\begin{definition}[V\'amos network code and capacity]
\label{def:vamos-code}
Let $\alpha$ be a finite alphabet with $|\alpha| \ge 2$, and let $k, n \in \N$. A \emph{$(k,n)$-code} on the V\'amos network $N_V$ over $\alpha$ consists of four encoding maps
\begin{align*}
\mathrm{enc}_w &: (\alpha^k)^4 \to \alpha^n, &
\mathrm{enc}_x &: (\alpha^k)^2 \times \alpha^n \to \alpha^n, \\
\mathrm{enc}_y &: (\alpha^k)^2 \times \alpha^n \to \alpha^n, &
\mathrm{enc}_z &: (\alpha^k)^2 \times \alpha^n \to \alpha^n,
\end{align*}
and five decoding maps $\mathrm{dec}_b, \mathrm{dec}_a, \mathrm{dec}_{bc}, \mathrm{dec}_d, \mathrm{dec}_c$ such that for all source messages $(a,b,c,d) \in (\alpha^k)^4$, setting sequentially
\[
w = \mathrm{enc}_w(a,b,c,d),\quad
x = \mathrm{enc}_x(a,b,w),\quad
y = \mathrm{enc}_y(b,c,x),\quad
z = \mathrm{enc}_z(c,d,y),
\]
every receiver decodes without error:
\begin{align*}
\mathrm{dec}_b(d,x,z) &= b, &
\mathrm{dec}_a(b,c,d,z) &= a, &
\mathrm{dec}_{bc}(a,d,w,z) &= (b,c), \\
\mathrm{dec}_d(a,b,c,y) &= d, &
\mathrm{dec}_c(a,w,y) &= c.
\end{align*}
The set of \emph{achievable rates} is
\[
\mathrm{AchievableRates} \;=\; \bigl\{\, k/n \in \R : \exists\,\text{finite }\alpha\text{ with }|\alpha|\ge 2,\ n > 0,\text{ and a }(k,n)\text{-code over }\alpha \,\bigr\},
\]
and the \emph{coding capacity} of $N_V$ is $C(N_V) = \sup \mathrm{AchievableRates}$.
\end{definition}

Drawing $(a,b,c,d)$ uniformly at random from $(\alpha^k)^4$ and normalizing all Shannon entropies by $n \log |\alpha|$ produces an entropy vector $h \in \R_{\ge 0}^{2^8-1}$ on $\{a,b,c,d,w,x,y,z\}$ lying in the \emph{eight-variable Shannon relaxation} $\calP(N_V)$ of~\cite[eqs.~(95)--(103)]{DFZ11} at normalized rate $\rho = k/n$:
\begin{itemize}[leftmargin=*,nosep]
\item \emph{Polymatroid (Shannon) inequalities:} $h(\varnothing)=0$, monotonicity $h(S) \le h(T)$ for $S \subseteq T$, and submodularity $h(S\cup T) + h(S\cap T) \le h(S) + h(T)$.
\item \emph{Source independence and uniform rate $\rho$:} $h(a)=h(b)=h(c)=h(d)=\rho$ and $h(abcd)=4\rho$.
\item \emph{Unit edge capacities:} $h(w), h(x), h(y), h(z) \le 1$.
\item \emph{Nine functional dependencies:}
\begin{align}
\label{eq:dfz-deps}
h(w \mid abcd) &= 0, & h(x \mid abw) &= 0, & h(y \mid bcx) &= 0, \nonumber\\
h(z \mid cdy) &= 0, & h(b \mid dxz) &= 0, & h(a \mid bcdz) &= 0, \\
h(bc \mid adwz) &= 0, & h(d \mid abcy) &= 0, & h(c \mid awy) &= 0. \nonumber
\end{align}
\end{itemize}
We write juxtaposition for subset unions (e.g.\ $abw = \{a,b,w\}$) and denote the canonical four-tuple grouping by
\begin{equation}
\label{eq:canonical-groups}
A = (c,y), \qquad B = (b,x), \qquad C = (d,z), \qquad D = (a,w).
\end{equation}
On $\calP(N_V)$, pure Shannon inequalities permit $\rho \le 1$, while imposing Ingleton's inequality on $(A,B,C,D)$ recovers the linear-code capacity $5/6$~\cite{DFZ07}. Among universal non-Shannon inequalities applied to $(A,B,C,D)$, Zhang--Yeung~\cite{ZY98} gives $10/11$~\cite{DFZ07} and DFZ~\cite[eq.~(122)]{DFZ11} gives $19/21$.

\subsection{A Four-Step Pair-Clone Non-Shannon Inequality}
\label{sec:ineq}

Why did published catalogues stall at $19/21$? On $\calP(N_V)$, all $214$ DFZ inequalities~\cite{DFZ11} and all $435$ Csirmaz inequalities~\cite{Csirmaz13} stop at $19/21$, and adding the two Mat\'u\v{s} infinite families~\cite{Matus07} (which give $10/11$ on their own) or Chang's six-auxiliary program \texttt{P}~\cite{Chang26} to the catalogues leaves $19/21$ unchanged. Inspecting the optimal face at $\rho = 19/21$ reveals complete rigidity on the fifteen grouped entropies of $(A,B,C,D)$: the entire face projects to a single point on the rate-parametrized line $Q(\rho, 0, 0)$ (Section~\ref{sec:square}) with $\varepsilon = 1 - \rho$, Ingleton deficit
\[
G(A,B,C,D) \;:=\; I(A;B) - I(A;B \mid C) - I(A;B \mid D) - I(C;D) \;=\; 6\rho - 5,
\]
and nine mutual information terms satisfying
\begin{equation}
\label{eq:ray-profile}
I(B;C \mid A) \;=\; I(A;D \mid B) \;=\; \varepsilon,
\end{equation}
while the remaining seven terms $I(A;B\mid C)$, $I(A;C\mid B)$, $I(A;B\mid D)$, $I(B;D\mid A)$, $I(C;D)$, $I(C;D\mid A)$, and $I(C;D\mid B)$ all equal $2\varepsilon$. Because \emph{both} $I(B;C\mid A)$ and $I(A;D\mid B)$ are half as large as the other seven terms, beating $19/21$ favors a two-sided inequality weighting both sides efficiently, whereas DFZ~\cite[eq.~(122)]{DFZ11} leans on one side and Chang's program \texttt{P} targets the symmetric Ingleton-score corner where $I(C;D)=0$.

To construct a new inequality directly against this profile, we use the \emph{copy lemma}~\cite{ZY98,DFZ11}. In plain terms, given any genuine finite joint distribution of some random variables, we may hold a chosen subset $Z$ fixed and independently resample a subset $X$ from its conditional distribution given $Z$, producing a fresh copy $X'$ that has the same joint law with $Z$ as $X$ does and is conditionally independent of all previously generated variables given $Z$. Applying Shannon's inequalities on the enlarged system and eliminating the auxiliary copy variables yields a universally valid inequality on the original four variables.

Searching four-step, six-auxiliary copy programs against the profile~\eqref{eq:ray-profile} uncovered the program \texttt{B2\_11}, whose third step resamples a \emph{pair} jointly and whose fourth step switches sides:
\begin{align}
\label{eq:copy-program}
(R,S) &\sim (C,D) \mid (A,B), & T &\sim B \mid (A,D,S), \nonumber\\
(U,V) &\sim (B,S) \mid (A,D,R), & Q &\sim A \mid (B,D,R,U).
\end{align}
Here we write $Q$ for the final auxiliary variable to avoid collision with the network edge $w$.

\begin{theorem}[Standalone four-variable non-Shannon inequality]
\label{thm:four-var}
For every finite joint probability distribution of four random variables $(A, B, C, D)$,
\begin{align}
\label{eq:four-var-ineq}
6\,I(A;B) \;\le\;& 6\,I(A;B \mid C) + I(A;C \mid B) + 2\,I(B;C \mid A) \nonumber\\
&+ 8\,I(A;B \mid D) + 8\,I(A;D \mid B) + 5\,I(B;D \mid A) + 6\,I(C;D).
\end{align}
\end{theorem}

\begin{proof}
Starting from any finite joint distribution of $(A,B,C,D)$, apply the four sequential conditional independent gluings in~\eqref{eq:copy-program} to obtain a finite ten-variable joint distribution on $(A,B,C,D,\allowbreak R,S,T,U,V,Q)$. Multiplying~\eqref{eq:four-var-ineq} by $2$, the difference between the right-hand side and the left-hand side expands identically across all $2^{10}-1 = 1{,}023$ subset entropies as a linear combination of $113$ elemental Shannon submodularity inequalities (each with a \emph{nonnegative integer} multiplier) and $34$ copy equalities (with \emph{signed integer} multipliers; $22$ of the $34$ equality multipliers are negative in the archived named certificate, which simply reverses those equalities). The $34$ copy equalities consist of $30$ ordinary marginal copy identities of the form $H(\phi(S)) = H(S)$ and $4$ conditional independence identities ($I(RS;CD \mid AB)=0$, $I(T;BCR \mid ADS)=0$, $I(UV;BCST \mid ADR)=0$, and $I(Q;ACSTV \mid BDRU)=0$). No simultaneous-swap exchangeability identity is needed.

The exact $113$ nonnegative Shannon multipliers and $34$ signed equality multipliers are archived in \texttt{certificates/\allowbreak lean\_\allowbreak certificate.json} and \texttt{cert\_\allowbreak standalone\_\allowbreak 6term\_\allowbreak 28\_\allowbreak 31.json}, re-verified in exact rational arithmetic (\texttt{verify\_\allowbreak all\_\allowbreak certificates.py} and \texttt{make\_\allowbreak lean\_\allowbreak certificate.py}), and machine-checked from first principles via \texttt{FinDist.glue} and polynomial identity (\texttt{ring}) in \texttt{VamosCapacity/\allowbreak Inequality.lean} as \textup{\texttt{VamosCapacity.\allowbreak Inequality.\allowbreak vamos\_\allowbreak four\_\allowbreak var\_\allowbreak ineq}}.
\end{proof}

\begin{remark}[Network orientation, alignment, and intermediate pure-copy bounds]
\label{rem:dfz180}
Swapping both pairs $(A \leftrightarrow B, C \leftrightarrow D)$ puts~\eqref{eq:four-var-ineq} into the network orientation aligned with~\eqref{eq:canonical-groups}:
\begin{align}
\label{eq:four-var-swapped}
6\,I(A;B) \;\le\;& 8\,I(A;B\mid C) + 5\,I(A;C\mid B) + 8\,I(B;C\mid A) \nonumber\\
&+ 6\,I(A;B\mid D) + 2\,I(A;D\mid B) + I(B;D\mid A) + 6\,I(C;D).
\end{align}
Orientation matters sharply when evaluating a single inequality in the fixed order $(A,B,C,D) = ((c,y),(b,x),(d,z),(a,w))$ via the square score $P_F(x,y)$ of Section~\ref{sec:square}:

\begin{center}
\small
\begin{tabular}{@{} l l c c @{}}
\toprule
Inequality in fixed order $(A,B,C,D)$ & $6P_F(x,y)$ & Maximizer $(x,y)$ & Single-row bound \\
\midrule
\eqref{eq:four-var-ineq} as printed & $62 + 5x - 7y$ & $(1,0)$ & $61/67 \approx 0.91045$ \\
Swapped network orientation~\eqref{eq:four-var-swapped} & $62 - x - 9y$ & $(0,0)$ & $28/31 \approx 0.90323$ \\
Average of~\eqref{eq:four-var-ineq} and~\eqref{eq:four-var-swapped} & $62 + 2x - 8y$ & $(1,0)$ & $29/32 = 0.90625$ \\
\bottomrule
\end{tabular}
\end{center}

\noindent Notably,~\eqref{eq:four-var-swapped} shares the exact multiset of coefficients with DFZ inequality~\#180~\cite{DFZ11} except that two weights trade places; comparing best origin costs across orientations, this realignment lowers the cost on the V\'amos ray from $63$ to $62$ (DFZ~\#180 has cost $65$ in its literal printed order) and drops the rate bound from $19/21$ to $28/31$. Along the way, five-auxiliary pure copy programs already beat $19/21$: the chain \texttt{P5} ($rs=cd:ab$; $t=b:ads$; $u=b:adr$; $v=b:adru$), which copies a single variable at every step after the first, certifies $234/259 \approx 0.903475$ (\texttt{certificates/\allowbreak cert\_\allowbreak P5\_\allowbreak 234\_\allowbreak 259.json}), while extending it to $7$ auxiliaries gives $664/735 \approx 0.903401$ numerically (a floating-point LP value without an archived certificate), still weaker than the $6$-auxiliary pair-clone \texttt{B2\_11} at $28/31$.
\end{remark}

\subsection{From the Four-Variable Inequality to \texorpdfstring{$5/6 \le C(N_V) \le 28/31$}{5/6 <= C(NV) <= 28/31}}
\label{sec:vamos-capacity-proof}

\begin{theorem}[V\'amos network coding capacity bounds]
\label{thm:vamos-capacity}
Let $N_V$ be the V\'amos network of Definition~\ref{def:vamos-code}.
\begin{enumerate}[label=\textup{(\roman*)},leftmargin=*,nosep]
\item For every finite alphabet $\alpha$ with $|\alpha| \ge 2$, every $k,n \in \N$, and every $(k,n)$-code on $N_V$ over $\alpha$,
\[
31k \;\le\; 28n.
\]
\item The set $\mathrm{AchievableRates}$ is bounded above, and the coding capacity satisfies
\[
\frac{5}{6} \;\le\; C(N_V) \;\le\; \frac{28}{31} \;<\; \frac{19}{21}.
\]
\end{enumerate}
\end{theorem}

\begin{proof}
For~(i), let $(a,b,c,d)$ be uniform on $(\alpha^k)^4$, let $(w,x,y,z)$ be the induced edge words of the $(k,n)$-code, and write $H_{\mathrm{all}} = H(a,b,c,d) = 4k\log|\alpha|$. Substitute the canonical pairs $(A,B,C,D) = ((c,y),(b,x),(d,z),(a,w))$ into the swapped network orientation~\eqref{eq:four-var-swapped} (equivalently, substitute $((b,x),\allowbreak (c,y),\allowbreak (a,w),\allowbreak (d,z))$ directly into~\eqref{eq:four-var-ineq}).

By the nine functional dependencies~\eqref{eq:dfz-deps}, each of $CD = adwz$, $ABC = bcdxyz$, $ABD = abcwxy$, and $ABCD$ determines all four sources and edges, so their entropies all equal $H_{\mathrm{all}}$. Each of the eight mutual-information terms in~\eqref{eq:four-var-swapped} then admits a one-line Shannon/dependency estimate. For example, for $I(A;B) = H(cy) + H(bx) - H(bcxy)$, the dependency $H(y \mid bcx) = 0$ gives $H(bcxy) = H(bcx)$, so
\[
I(A;B) - \bigl(H(cy) - H(c)\bigr) \;=\; H(bx) + H(c) - H(bcx) - H(y \mid bcx) \;=\; I(bx; c) - H(y \mid bcx) \;\ge\; 0.
\]
The remaining seven estimates follow identically; all eight bounds and their exact slack identities are tabulated in Table~\ref{tab:b7}.

\begin{table}[htbp]
\centering
\caption{The eight Shannon/dependency estimates turning~\eqref{eq:four-var-swapped} into~\eqref{eq:62-56}. In each row, the difference between the bound and the mutual information equals the listed nonnegative mutual informations minus zero-valued dependencies (signs reversed on row~1, which is a lower bound).}
\label{tab:b7}
\footnotesize
\setlength{\tabcolsep}{3pt}
\begin{tabular}{@{} r l l l @{}}
\toprule
Wt. & Term & Estimate & Exact slack identity \\
\midrule
$-6$ & $I(A;B)$ & $\ge H(cy) - H(c)$ & $I(bx;c) - H(y\mid bcx)$ \\
$+8$ & $I(A;B\mid C)$ & $\le H(cy) + H(d) + H(x) - H_{\mathrm{all}}$ & $I(cy;d) + I(dz;x) - H(z\mid cdy) - H(b\mid dxz)$ \\
$+5$ & $I(A;C\mid B)$ & $\le H(c) + H(dz) + H(x) - H_{\mathrm{all}}$ & $I(bx;c) + I(dz;x) - H(y\mid bcx) - H(b\mid dxz)$ \\
$+8$ & $I(B;C\mid A)$ & $\le H(bx) + H(c) + H(d) - H_{\mathrm{all}}$ & $I(bx;c) + I(cy;d) - H(y\mid bcx) - H(z\mid cdy)$ \\
$+6$ & $I(A;B\mid D)$ & $\le H(y) + H(aw) + H(b) - H_{\mathrm{all}}$ & $I(aw;y) + I(aw;b) - H(c\mid awy) - H(x\mid abw)$ \\
$+2$ & $I(A;D\mid B)$ & $\le H(c) + H(aw) + H(b) - H_{\mathrm{all}}$ & $I(bx;c) + I(aw;b) - H(y\mid bcx) - H(x\mid abw)$ \\
$+1$ & $I(B;D\mid A)$ & $\le H(c) + H(bx) + H(aw) + H(y) - H(cy) - H_{\mathrm{all}}$ & $I(bx;c) + I(aw;y) - H(y\mid bcx) - H(c\mid awy)$ \\
$+6$ & $I(C;D)$ & $= H(dz) + H(aw) - H_{\mathrm{all}}$ & $0$ \\
\bottomrule
\end{tabular}
\end{table}

Weighting the eight rows of Table~\ref{tab:b7} by $(-6, 8, 5, 8, 6, 2, 1, 6)$ leaves every remaining pair entropy $H(cy), H(bx), H(aw), H(dz)$ with a nonnegative coefficient ($1, 9, 15, 11$, respectively). Applying subadditivity $H(pq) \le H(p) + H(q)$ to those four pairs and substituting $H_{\mathrm{all}} = H(a) + H(b) + H(c) + H(d)$ yields the exact linear inequality
\begin{equation}
\label{eq:62-56}
21 H(a) + 19 H(b) + 13 H(c) + 9 H(d) \;\le\; 15 H(w) + 22 H(x) + 8 H(y) + 11 H(z).
\end{equation}
Since $H(a)=H(b)=H(c)=H(d)=k\log|\alpha|$ and $H(w), H(x), H(y), H(z) \le n\log|\alpha|$ with $\log|\alpha| > 0$ (as $|\alpha| \ge 2$), \eqref{eq:62-56} gives $62k \le 56n$, i.e.\ $31k \le 28n$.

For~(ii), part~(i) shows that $28/31$ is an upper bound for $\mathrm{AchievableRates}$, so $\mathrm{AchievableRates}$ is bounded above and $C(N_V) \le 28/31 < 19/21$ (an improvement of $\frac{19}{21} - \frac{28}{31} = \frac{1}{651}$). For the lower bound $5/6 \le C(N_V)$, an explicit binary linear $(5,6)$-code over $\F_2$ (such as any of the four corner codes $L_{ij}$ in Lemma~\ref{lem:corner-codes}, or \texttt{code56} in \texttt{VamosCapacity/\allowbreak Network.lean}) witnesses $5/6 \in \mathrm{AchievableRates}$, ruling out vacuous supremum degeneracies.
\end{proof}

\begin{remark}[Lean~4 formalization]
Both parts of Theorem~\ref{thm:vamos-capacity} are machine-checked without \texttt{sorry} in \texttt{VamosCapacity/} and exported via \texttt{Challenge.lean} and \texttt{Solution.lean} inside namespace \textup{\texttt{VamosCapacity}}. Notably, \textup{\texttt{vamos\_rate\_bound}} requires no decidable-equality hypothesis on $\alpha$, and \textup{\texttt{vamos\_capacity\_bounds}} certifies both $\mathrm{BddAbove}$ and $5/6 \le C(N_V)$ so that Lean's real-valued \texttt{sSup} cannot degenerate to $0$. See Section~\ref{sec:repro} for full build and axiom-audit details.
\end{remark}

\section{Two-Parameter Square Reduction and Single-Inequality Attainment}
\label{sec:square}

We now turn to the structural question: \emph{how low can all four-variable information inequalities push the V\'amos rate bound?} In this section we fix the canonical grouping~\eqref{eq:canonical-groups} and analyze the exact optimum; in Section~\ref{sec:all-views} we prove that varying the four groups buys nothing further.

Let $\overline{\Gamma}_4^* \subset \R^{15}$ denote the closure of the four-variable entropic cone (the \emph{almost-entropic cone}, which is a closed convex cone~\cite[Theorem~8]{Csirmaz25}), and let $\Gamma_4^* \subseteq \overline{\Gamma}_4^*$ denote the set of exact finite four-variable entropy vectors. A \emph{valid canonical four-group row} is a real linear functional $F : \R^{15} \to \R$ satisfying $F(v) \ge 0$ for all $v \in \overline{\Gamma}_4^*$. On $\calP(N_V)$ at normalized rate $\rho$, write $\pi_{\mathrm{can}}(h) \in \R^{15}$ for the fifteen subset entropies of $(A,B,C,D) = ((c,y),(b,x),(d,z),(a,w))$, and define
\begin{align*}
K(F) &\;:=\; \max\,\bigl\{\, \rho : \exists\, h \in \calP(N_V)\text{ at rate }\rho\text{ with } F(\pi_{\mathrm{can}}(h)) \ge 0 \,\bigr\}, \\
\Kstar &\;:=\; \max\,\bigl\{\, \rho : \exists\, h \in \calP(N_V)\text{ at rate }\rho\text{ with } \pi_{\mathrm{can}}(h) \in \overline{\Gamma}_4^* \,\bigr\}, \\
\Kfin &\;:=\; \sup\,\bigl\{\, \rho : \exists\, h \in \calP(N_V)\text{ at rate }\rho\text{ with } \pi_{\mathrm{can}}(h) \in \Gamma_4^* \,\bigr\}.
\end{align*}
Because $\overline{\Gamma}_4^*$ is the intersection of all valid halfspaces $\{v : F(v) \ge 0\}$, $\Kstar$ is the maximum rate permitted after adjoining \emph{all} universally valid homogeneous linear information inequalities on $(A,B,C,D)$.

\subsection{The Two-Parameter Square \texorpdfstring{$Q(\rho,s,t)$}{Q(rho,s,t)} and Four Binary Linear Corner Codes}
\label{sec:corners}

At any fixed rate $\rho \in [5/6, 1]$, every canonical projection $\pi_{\mathrm{can}}(h)$ of a feasible table $h \in \calP(N_V)$ has $H(CD)$, all four triples, and $H(ABCD)$ equal to $4\rho$, while $H(c,y) \le 1+\rho$ and $H(b,x) \le 1+\rho$. Recording the two shortfalls $s = 1+\rho - H(c,y)$ and $t = 1+\rho - H(b,x)$ (each in $[0, 1-\rho]$) selects a unique canonical representative $Q(\rho, s, t)$:
\begin{align}
\label{eq:Q-def}
H_Q(A) &= 1+\rho-s, & H_Q(B) &= 1+\rho-t, \nonumber\\
H_Q(C) = H_Q(D) &= 1+\rho, & H_Q(BC) = H_Q(AD) &= 2+\rho, \\
H_Q(AB) &= 1+2\rho-t, & H_Q(AC) &= 1+2\rho-s, \nonumber\\
H_Q(BD) &= 1+2\rho, & H_Q(S) &= 4\rho \quad (S \in \{CD, \text{all triples}, ABCD\}). \nonumber
\end{align}
As illustrated in Figure~\ref{fig:pyramid}, the four corners at $\rho = 5/6$ are realized by actual binary linear $(5,6)$-codes $L_{00}, L_{10}, L_{01}, L_{11}$, and the apex at $\rho = 1$ is realized by the V\'amos matroid table $V$.

To compare an arbitrary feasible profile $p = \pi_{\mathrm{can}}(h)$ against $Q(\rho, s, t)$, let $\calV \subset \R^{15}$ be the ten-dimensional subspace on which $H(CD)$, all four triples, and $H(ABCD)$ coincide. On $\calV$, define $G = I(A;B) - I(A;B\mid C) - I(A;B\mid D) - I(C;D)$ and the nine mutual information terms $J_1, \dots, J_9$ listed in Table~\ref{tab:basis}. Let $U := Q(1,0,0) \in \calV$, and let $E_1, \dots, E_9 \in \calV$ be the entropy vectors of the nine elementary binary laws in Table~\ref{tab:basis} (distinct from the four eight-variable linear corner codes $L_{ij}$).

\begin{table}[htbp]
\centering
\caption{The ten-dimensional Mat\'u\v{s}--Csirmaz basis on $\calV$, its evaluation on $Q(\rho,s,t)$ (with $\varepsilon = 1-\rho$), and the nine dual binary laws $E_1,\dots,E_9$ (digits $0,1,2,3$ encode $0,X,Y,X\oplus Y$ for independent fair bits $X,Y$).}
\label{tab:basis}
\small
\begin{tabular}{@{} c l l c c l l c @{}}
\toprule
$i$ & Term $J_i$ & $J_i(Q(\rho,s,t))$ & Law $E_i$ & $i$ & Term $J_i$ & $J_i(Q(\rho,s,t))$ & Law $E_i$ \\
\midrule
$1$ & $I(A;B\mid C)$ & $2\varepsilon - s$ & \texttt{1101} & $6$ & $I(B;D\mid A)$ & $2\varepsilon + s - t$ & \texttt{0101} \\
$2$ & $I(A;C\mid B)$ & $2\varepsilon$ & \texttt{1010} & $7$ & $I(C;D)$ & $2\varepsilon$ & \texttt{1111} \\
$3$ & $I(B;C\mid A)$ & $\varepsilon - t$ & \texttt{0110} & $8$ & $I(C;D\mid A)$ & $2\varepsilon$ & \texttt{1023} \\
$4$ & $I(A;B\mid D)$ & $2\varepsilon$ & \texttt{1110} & $9$ & $I(C;D\mid B)$ & $2\varepsilon + t$ & \texttt{0123} \\
$5$ & $I(A;D\mid B)$ & $\varepsilon$ & \texttt{1001} & — & $G$ & $6\rho - 5$ & $U = Q(1,0,0)$ \\
\bottomrule
\end{tabular}
\end{table}

Direct evaluation on $(U, E_1, \dots, E_9)$ gives the $10 \times 10$ identity matrix for $(G, J_1, \dots, J_9)$, so every $v \in \calV$ admits the unique basis expansion (the restriction of~\cite[eq.~(10)]{MatusCsirmaz16} to zero coefficient on the uniform rank-$3$ ray)
\begin{equation}
\label{eq:basis-expansion}
v \;=\; G(v)\,U + \sum_{i=1}^9 J_i(v)\,E_i.
\end{equation}

\begin{lemma}[Four binary linear corner codes and pyramid extension]
\label{lem:corner-codes}
For each $(i,j) \in \{0,1\}^2$, there exists a binary linear $(5,6)$-code on $N_V$ whose normalized eight-variable entropy vector $L_{ij} \in \calP(N_V)$ satisfies $\pi_{\mathrm{can}}(L_{ij}) = Q(5/6, i/6, j/6)$. Moreover, letting $V \in \calP(N_V)$ denote the rank-$4$ sparse paving V\'amos matroid rank function
\begin{equation}
\label{eq:V-def}
V(S) \;=\; \begin{cases}
3 & \text{if } S \in \{AB, AC, AD, BC, BD\}, \\
\min(|S|, 4) & \text{otherwise},
\end{cases}
\end{equation}
the five-table mixture
\begin{equation}
\label{eq:square-mixture}
h(\rho,x,y) \;=\; (6\rho-5)\,V + 6(1-\rho)\sum_{i,j=0}^1 p_i(x) p_j(y)\, L_{ij}, \qquad p_0(z) = 1-z,\ p_1(z) = z,
\end{equation}
lies in $\calP(N_V)$ at rate $\rho$ and satisfies $\pi_{\mathrm{can}}(h(\rho,x,y)) = Q(\rho, (1-\rho)x, (1-\rho)y)$ for every $\rho \in [5/6, 1]$ and $(x,y) \in [0,1]^2$.
\end{lemma}

\begin{proof}
Build each binary linear $(5,6)$-code $L_{ij}$ as the independent concatenation of three $(*,2)$-blocks (two bits per edge per block), with all sums over $\F_2$:
\begin{itemize}[leftmargin=*,nosep]
\item \emph{Blocks 1 and 2:} Take the two length-$2$ linear codes of~\cite[proof of Theorem~7.3]{DFZ14} specialized to $\F_2$, with source bit counts $(2,2,1,2)$ and $(2,1,2,2)$ for $(a,b,c,d)$.
\item \emph{Block 3 (switched by $i,j \in \{0,1\}$):} Take independent uniform bits $a$, $(b_1, b_2)$, $(c_1, c_2)$, $d$ (source dimensions $(1,2,2,1)$) and define the four $2$-bit edge packets by
\begin{align*}
w &= (c_2,\; d + b_1), &
x &= \bigl(b_1 + (1-j)d,\; a + d\bigr), \\
y &= \bigl(c_1 + (1-i)(a + d + b_1),\; a + d + b_2\bigr), &
z &= (c_1,\; a + b_2).
\end{align*}
\end{itemize}
Every encoder uses only its available inputs: $x$ recovers $d = w_2 + b_1$ from $(b,w)$; $y$ uses $x_2 = a+d$ from $(b,c,x)$; and $z$ uses $z_2 = y_2 + d = a + b_2$ from $(c,d,y)$. Every receiver decodes uniquely: $(d,x,z)$ gives $a = x_2 + d$, then $b_1 = x_1 + (1-j)d$ and $b_2 = z_2 + a$; $(b,c,d,z)$ gives $a = z_2 + b_2$; $(a,d,w,z)$ gives $b_1 = w_2 + d$, $b_2 = z_2 + a$, $c_1 = z_1$, $c_2 = w_1$; $(a,b,c,y)$ gives $d = y_2 + a + b_2$; and $(a,w,y)$ gives $c_1 = y_1 + (1-i)(a + w_2)$ and $c_2 = w_1$.

The unnormalized grouped $\F_2$-ranks of the three blocks appear in Table~\ref{tab:block-ranks}. Summing across the three blocks gives $5$ source bits per source, $6$ edge bits per edge, and grouped ranks $6\,Q(5/6, i/6, j/6)$; dividing by $6$ yields $L_{ij}$.

For the apex $V$, the five four-element sets $AB, AC, AD, BC, BD$ intersect pairwise in at most two elements, so~\eqref{eq:V-def} is the rank function of the rank-$4$ sparse paving V\'amos matroid. Its singletons have rank $1$, $V(abcd)=4$, the triplets $abw, bcx, cdy, dxz, awy$ lie in the five circuit-hyperplanes (rank $3$), and $bcdz, adwz, abcy$ have rank $4$; thus $V \in \calP(N_V)$ at rate $1$ with $\pi_{\mathrm{can}}(V) = Q(1,0,0)$. Since $\calP(N_V)$ is defined by linear constraints and the weights in~\eqref{eq:square-mixture} are nonnegative and sum to $1$, $h(\rho,x,y) \in \calP(N_V)$ has rate $\rho$ and projection $Q(\rho, (1-\rho)x, (1-\rho)y)$.
\end{proof}

\begin{table}[htbp]
\centering
\caption{Unnormalized $\F_2$-ranks of the three $(*,2)$-blocks forming the four binary linear $(5,6)$-codes $L_{ij}$ ($i,j\in\{0,1\}$). The final column gives the common rank of $CD$, all four triples, and $ABCD$.}
\label{tab:block-ranks}
\small
\begin{tabular}{@{} l r r r r r r r r r r @{}}
\toprule
Block & $A$ & $B$ & $C$ & $D$ & $AB$ & $AC$ & $BC$ & $AD$ & $BD$ & $CD$ and larger \\
\midrule
DFZ Block~1 & $3$ & $4$ & $4$ & $4$ & $5$ & $5$ & $6$ & $6$ & $6$ & $7$ \\
DFZ Block~2 & $4$ & $3$ & $4$ & $4$ & $5$ & $6$ & $6$ & $6$ & $5$ & $7$ \\
Switched Block~3 & $4-i$ & $4-j$ & $3$ & $3$ & $6-j$ & $5-i$ & $5$ & $5$ & $5$ & $6$ \\
\midrule
Sum ($= 6\,Q(5/6, i/6, j/6)$) & $11-i$ & $11-j$ & $11$ & $11$ & $16-j$ & $16-i$ & $17$ & $17$ & $16$ & $20$ \\
\bottomrule
\end{tabular}
\end{table}

\begin{theorem}[Two-parameter square reduction]
\label{thm:square}
Let $\mathcal{C} \subseteq \R^{15}$ be any convex cone containing the nine binary laws $E_1, \dots, E_9$ (in particular, $\mathcal{C} = \overline{\Gamma}_4^*$, or the intersection of any family of valid canonical four-group halfspaces $\{F \ge 0\}$). If $h \in \calP(N_V)$ has rate $\rho \in [5/6, 1]$ and $p = \pi_{\mathrm{can}}(h) \in \mathcal{C}$, then setting $s = 1+\rho-p(A)$ and $t = 1+\rho-p(B)$ we have $0 \le s,t \le 1-\rho$ and $Q(\rho,s,t) \in \mathcal{C}$.

Consequently, for any finite or infinite family $\mathcal{F}$ of valid canonical four-group rows, writing $a_F := -F(U)$, $\beta_{F,i} := F(E_i) \ge 0$, and
\begin{equation}
\label{eq:score-PF}
d(x,y) := (2-x,\, 2,\, 1-y,\, 2,\, 1,\, 2+x-y,\, 2,\, 2,\, 2+y), \qquad
P_F(x,y) := 6 + \frac{\beta_F \cdot d(x,y)}{a_F}
\end{equation}
whenever $a_F > 0$, the exact maximum rate over $\calP(N_V)$ subject to $\{F(\pi_{\mathrm{can}}(h)) \ge 0 : F \in \mathcal{F}\}$ is $1$ if no $F \in \mathcal{F}$ has $a_F > 0$, and otherwise equals
\begin{equation}
\label{eq:square-opt}
\KLP(\mathcal{F}) \;=\; 1 - \frac{1}{D}, \qquad\text{where}\quad D \;=\; \max_{(x,y)\in[0,1]^2} \inf_{F \in \mathcal{F}:\, a_F > 0} P_F(x,y).
\end{equation}
\end{theorem}

\begin{proof}
Let $h \in \calP(N_V)$ have rate $\rho \in [5/6, 1]$ and set $p = \pi_{\mathrm{can}}(h) \in \calV$. By unit edge capacities and $h(b)=h(c)=\rho$, we have $p(A) = h(cy) \le 1+\rho$ and $p(B) = h(bx) \le 1+\rho$, so $s, t \ge 0$. Moreover, $h(abcy) = 4\rho$ implies $p(A) = h(cy) \ge 4\rho - h(a) - h(b) = 2\rho$, and $h(acbx) = h(abcxy) = 4\rho$ implies $p(B) = h(bx) \ge 2\rho$; hence $s, t \le 1-\rho$.

Define the seven nonnegative network slacks
\begin{align*}
c_0 &= 1+\rho-p(C), & d_0 &= 1+\rho-p(D), & u &= p(B)+\rho-p(AB), \\
v &= p(A)+\rho-p(AC), & w_0 &= p(C)+1-p(BC), \\
r_0 &= p(D)+1-p(AD), & \ell_0 &= p(D)+\rho-p(BD).
\end{align*}
Nonnegativity of $c_0, d_0$ follows from unit edge caps, while $u, v, w_0, r_0, \ell_0 \ge 0$ follow from~\eqref{eq:dfz-deps} via $h(bxc)=h(bxcy)$, $h(cyd)=h(cydz)$, $h(dzx)=h(bxdz)$, $h(awy)=h(cyaw)$, and $h(awb)=h(bxaw)$. Writing $q = Q(\rho,s,t)$, direct algebraic substitution gives $G(q) = 6\rho-5 \ge 0$ and
\begin{align*}
G(p) - G(q) &= u + v + w_0 + c_0 + 2d_0 + r_0 + \ell_0 \;\ge\; 0, \\
J(q) - J(p) &= (v+w_0,\; u+c_0+w_0,\; u+v,\; d_0+r_0+\ell_0,\; u+d_0+\ell_0, \\
&\qquad u+d_0+r_0,\; c_0+d_0,\; v+d_0+r_0,\; c_0+w_0+d_0+\ell_0) \;\ge\; 0.
\end{align*}
Since $J_i(p) \ge 0$ by Shannon submodularity, setting $\lambda = G(q)/G(p)$ if $G(p) > 0$ and $\lambda = 0$ otherwise gives $0 \le \lambda \le 1$ and, by~\eqref{eq:basis-expansion},
\begin{equation}
\label{eq:replacement}
q \;=\; \lambda\, p + \sum_{i=1}^9 \bigl(J_i(q) - \lambda J_i(p)\bigr)\, E_i,
\end{equation}
where every coefficient is nonnegative. Because $\mathcal{C}$ is a convex cone containing $p$ and $E_1, \dots, E_9$, we obtain $q \in \mathcal{C}$. Conversely, Lemma~\ref{lem:corner-codes} supplies an eight-variable extension $h(\rho,x,y) \in \calP(N_V)$ for every $Q(\rho, (1-\rho)x, (1-\rho)y)$.

For a valid row $F \ge 0$, $F(E_i) = \beta_{F,i} \ge 0$. If $a_F = -F(U) \le 0$, then $F(Q(\rho,s,t)) \ge 0$ everywhere on the square. If $a_F > 0$, setting $s = (1-\rho)x$, $t = (1-\rho)y$ gives $F(Q(\rho, (1-\rho)x, (1-\rho)y)) = a_F((1-\rho)P_F(x,y) - 1)$, which is nonnegative iff $\rho \le 1 - 1/P_F(x,y)$. All rows with $a_F > 0$ therefore hold iff $\rho \le 1 - 1/\inf_F P_F(x,y)$. The infimum of affine functions of $(x,y)$ is upper semicontinuous, so it attains its maximum on $[0,1]^2$, which yields~\eqref{eq:square-opt}.
\end{proof}

\begin{remark}[Catalogue check and why the origin $(0,0)$ is not always sufficient]
\label{rem:catalogue-square}
Evaluating~\eqref{eq:square-opt} across all $24$ permutations of each catalogued inequality (in \texttt{companion/\allowbreak all-views/\allowbreak square.py} with the DFZ and Csirmaz text extractions) shows that the exact LP rate strictly exceeds the origin prediction $1 - 1/P_F(0,0)$ in $36$ of $214$ DFZ~\cite{DFZ11} entries and $104$ of $435$ Csirmaz~\cite{Csirmaz13} entries (largest gap $27/29 - 25/27 = 4/783$ at DFZ~\#153 and Csirmaz~\#32). As tabulated in Remark~\ref{rem:dfz180}, our swapped network orientation~\eqref{eq:four-var-swapped} has $6P_F(x,y) = 62 - x - 9y$ with unique maximizer $(0,0)$, pinning the entire $\rho = 28/31$ grouped face to the single point $Q(28/31, 0, 0)$, whereas averaging~\eqref{eq:four-var-ineq} and~\eqref{eq:four-var-swapped} raises the exact bound to $29/32$ at $(1,0)$.
\end{remark}

\subsection{Single-Inequality Attainment and Exact Finite Realization}
\label{sec:duality}

In general, the strongest upper bound over an infinite family of valid inequalities on a closed convex cone is an \emph{infimum} of permitted maxima that need not be attained by any single inequality. On the closed convex cone $C = \{(x,y,z) \in \R^3 : y,z \ge 0,\ yz \ge x^2\}$ with segment $(t, 0, 1)$ ($0 \le t \le 1$), the constrained maximum is $t = 0$, yet every single valid linear inequality $ax+by+cz \ge 0$ on $C$ leaves a positive feasible value of $t$ (since $c > 0$ leaves slack near $t=0$, while $c = 0$ forces $a = 0$). On the V\'amos network, by contrast, a single canonical four-variable inequality \emph{does} attain $\Kstar$, and exact finite four-variable laws approach $\Kstar$ arbitrarily closely.

\begin{theorem}[Single-inequality attainment and finite-witness duality]
\label{thm:duality}
For the canonical grouping~\eqref{eq:canonical-groups} on the eight-variable Shannon relaxation $\calP(N_V)$,
\begin{equation}
\label{eq:duality-chain}
\Kfin \;=\; \Kstar \;=\; \min_F K(F),
\end{equation}
where the minimum ranges over all universally valid real-coefficient four-variable homogeneous linear information inequalities $F \ge 0$. In fact, every rate $\rho \in (5/6, \Kstar)$ admits an eight-variable Shannon table $h \in \calP(N_V)$ whose fifteen canonical grouped entropies coincide exactly with the entropy vector of four finite random variables.
\end{theorem}

\begin{lemma}[Strict-slack finite realization in $\calV$]
\label{lem:strict-slack}
Suppose $q \in \calV$ has $G(q) > 0$, and $p \in \calV \cap \overline{\Gamma}_4^*$ is almost entropic with $G(p) > 0$. If all nine residuals satisfy
\begin{equation}
\label{eq:nine-residuals}
w_i \;:=\; J_i(q) - \frac{G(q)}{G(p)}\,J_i(p) \;>\; 0 \qquad (1 \le i \le 9),
\end{equation}
then $q \in \Gamma_4^*$, i.e.\ $q$ is the exact entropy vector of four finite random variables.
\end{lemma}

\begin{proof}
By Chan and Grant~\cite[Proposition~3.2, eqs.~(23)--(24)]{ChanGrant12}, there exist exact finite quasi-uniform entropy vectors $h_n \in \Gamma_4^*$ and positive scalars $c_n > 0$ such that $r_n := c_n h_n \to p$ while preserving every zero conditional entropy of $p$. Since $p \in \calV$ has $H_p(AB \mid CD) = 0$ and $H_p(X \mid N\setminus X) = 0$ for every $X \in \{A,B,C,D\}$ ($N = ABCD$), every $r_n$ also lies in $\calV$ exactly.

By continuity, for sufficiently large $n$ we have $G(r_n) > 0$ and every residual $w_i(n) := J_i(q) - \frac{G(q)}{G(r_n)} J_i(r_n)$ is strictly positive. By~\eqref{eq:basis-expansion},
\[
q \;=\; \frac{c_n G(q)}{G(r_n)}\, h_n + \sum_{i=1}^9 w_i(n)\, E_i.
\]
From Table~\ref{tab:basis}, $E_7 = \texttt{1111}$ is the common fair bit (entropy $1$ on every nonempty subset). Split $w_7(n) > 0$ into nine strictly positive shares summing to $w_7(n)$. By Csirmaz~\cite[Lemma~6]{Csirmaz25}, for any finite entropy vector $h$, any $t > 0$, and any $\eta > 0$, the vector $t h + \eta E_7$ is exactly entropic. Applying this to $h_n$ and to each $E_i$ ($i \neq 7$) and concatenating the nine independent finite distributions realizes $q$ exactly.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:duality}]
\emph{Step 1: $\Kfin = \Kstar$.}
Clearly $\Kfin \le \Kstar$ by validity. Compactness of $[5/6,1] \times [0,1]^2$ and closedness of $\overline{\Gamma}_4^*$ give an optimal point $q_* = Q(\Kstar, s_*, t_*) \in \calV \cap \overline{\Gamma}_4^*$ via Theorem~\ref{thm:square}. Since $\Kstar > 5/6$ (e.g.\ by the elementary $7/8$ witness of Theorem~\ref{thm:grid-floor}, whose proof is independent of this theorem), $G(q_*) = 6\Kstar - 5 > 0$. Setting $q_0 = Q(5/6, 0, 0)$ gives $G(q_0) = 0$ and $J(q_0) = (2,2,1,2,1,2,2,2,2)/6 > 0$. For any $\rho \in (5/6, \Kstar)$, put $\theta = (\rho - 5/6)/(\Kstar - 5/6) \in (0,1)$ and $q_\theta = (1-\theta)q_0 + \theta q_*$. Then $q_\theta$ extends to $\calP(N_V)$ at rate $\rho$ by Lemma~\ref{lem:corner-codes}, $G(q_\theta) = \theta G(q_*) > 0$, and
\[
J_i(q_\theta) - \frac{G(q_\theta)}{G(q_*)} J_i(q_*) \;=\; (1-\theta) J_i(q_0) \;>\; 0 \qquad (1 \le i \le 9).
\]
Lemma~\ref{lem:strict-slack} gives $q_\theta \in \Gamma_4^*$, proving $\Kfin = \Kstar$.

\emph{Step 2: Closedness of the normalized coefficient set $\calB$.}
By Theorem~\ref{thm:square}, valid rows with $F(U) \ge 0$ are redundant on the square. Normalize every valid row with $F(U) < 0$ so that $F(U) = -1$, and put $b_i = F(E_i) \ge 0$ ($1 \le i \le 9$), so $F|_{\calV} = -G + b \cdot J$. Let $\calB \subset \R_{\ge 0}^9$ be the set of vectors $b$ arising from universally valid rows with $F(U) = -1$ (nonempty by~\cite[eq.~(122)]{DFZ11}). Writing $\Delta := I(A;B \mid CD)$, we claim:
\begin{equation}
\label{eq:B-closed}
b \in \calB \quad\Longleftrightarrow\quad b \ge 0 \ \text{ and }\ \widehat{F}_b := -G + b \cdot J + b_9 \Delta \text{ is universally valid on }\overline{\Gamma}_4^*.
\end{equation}
The reverse implication holds because $\Delta = 0$ on $\calV$, giving $\widehat{F}_b(U) = -1$ and $\widehat{F}_b(E_i) = b_i$. For the forward implication, let $F \ge 0$ realize $b$ and let $h \in \Gamma_4^*$. If $G(h) \le 0$, then $\widehat{F}_b(h) \ge 0$ by Shannon submodularity alone. If $G(h) > 0$, first take the tight part $T h$ by subtracting $\sum_{X \in S} H_h(X \mid N \setminus X)$ from $h(S)$, and then apply $B_A$, which subtracts $I_{Th}(A;B \mid CD)$ from every subset containing $A$ and from the complementary triple $BCD$. By Mat\'u\v{s} and Csirmaz~\cite[Theorem~1, Lemma~7, and proof of Theorem~4]{MatusCsirmaz16} (with $(i,j,k,\ell)=(C,D,A,B)$ so their Ingleton expression is $-G$), $M h := B_A T h$ lies in $\calV \cap \overline{\Gamma}_4^*$. Direct symbolic expansion (checked in \texttt{companion/\allowbreak all-views/\allowbreak duality.py}) gives $G(Mh) = G(h)$ and $J_i(Mh) = J_i(h) + \mathbf{1}_{i=9}\,\Delta(h)$, so $\widehat{F}_b(h) = F(Mh) \ge 0$. Thus $\calB$ is an intersection of closed halfspaces, hence closed and convex.

\emph{Step 3: Minimax attainment $\Kstar = \min_F K(F)$.}
For $b \in \calB$ and $z = (x,y) \in [0,1]^2$, write $P_b(z) := 6 + b \cdot d(x,y)$ with $d(x,y)$ from~\eqref{eq:score-PF}. By Theorem~\ref{thm:square}, $(1-\Kstar)^{-1} = \max_{z \in [0,1]^2} \inf_{b \in \calB} P_b(z)$. Let $S := \{(P_b(0,0), P_b(1,0), P_b(0,1), P_b(1,1)) : b \in \calB\} \subset \R^4$, which is convex, and set $D_* := \inf_{b \in \calB} \max_{z \in \{0,1\}^2} P_b(z)$. Since $\max_{z \in \{0,1\}^2} P_b(z) \ge P_b(0,0) \ge 6 + \sum_{i=1}^9 b_i$ and $\calB \subset \R_{\ge 0}^9$ is closed, $D_*$ is attained at some $b_* \in \calB$. Because $S$ is disjoint from $(-\infty, D_*)^4$, a separating functional $w \in \R^4 \setminus \{0\}$ with $\inf_{u \in S} w \cdot u \ge \sup_{v \in (-\infty, D_*)^4} w \cdot v$ must satisfy $w \ge 0$; normalizing $\sum_{r=1}^4 w_r = 1$ yields a convex combination $z_* \in [0,1]^2$ of the four corners such that $P_b(z_*) \ge D_*$ for all $b \in \calB$. Hence
\[
\frac{1}{1-\Kstar} \;=\; \max_{z \in [0,1]^2} \inf_{b \in \calB} P_b(z) \;=\; D_* \;=\; \max_{z \in [0,1]^2} P_{b_*}(z),
\]
so the single universally valid inequality $\widehat{F}_{b_*} \ge 0$ satisfies $K(\widehat{F}_{b_*}) = \Kstar$.
\end{proof}

\section{One Grouping Suffices Across All Four-Tuple Views}
\label{sec:all-views}

We now drop the restriction to the fixed grouping~\eqref{eq:canonical-groups}. Let a \emph{group} be any subset $S \subseteq \{a,b,c,d,\allowbreak w,x,y,z\}$ (allowing empties, repeats, and overlaps), and consider every universally valid homogeneous linear information inequality $F$ applied to any four groups $(S_1, S_2, S_3, S_4)$, optionally conditioned on a common subset $S_0 \subseteq \{a,b,c,d,\allowbreak w,x,y,z\}$ (including fewer than four groups by padding with empty sets). Let $\Kall$ be the maximum rate $\rho$ over $\calP(N_V)$ when all such inequalities across all four-tuple groupings are imposed simultaneously.

\subsection{The Six-Coefficient Necessary Criterion}
\label{sec:six-coeff}

Expand any globally valid homogeneous linear information inequality on the eight variables as
\[
F(h) \;=\; \sum_{\varnothing \neq S \subseteq \{a,b,c,d,w,x,y,z\}} f_S\, h(S) \;\ge\; 0,
\]
collecting identical subsets \emph{before} imposing any network dependencies~\eqref{eq:dfz-deps}. (Merging subsets equal on $N_V$ beforehand can alter the coefficients $f_S$ and falsely reject valid cuts, including~\eqref{eq:four-var-swapped}.)

\begin{theorem}[Six-coefficient criterion for improving on $V$]
\label{thm:six-coeff}
Let $V$ be the rate-$1$ V\'amos matroid rank table~\eqref{eq:V-def}, and let $F(h) = \sum_{S \neq \varnothing} f_S h(S) \ge 0$ be any universally valid homogeneous linear information inequality on the eight variables (of arbitrary arity, expanded before imposing network equalities). If $F(V) = -m < 0$, then
\begin{equation}
\label{eq:six-coeff}
f_{AB},\; f_{AC},\; f_{AD},\; f_{BC},\; f_{BD} \;\ge\; m, \qquad\text{and}\qquad f_{CD} \;\le\; -m.
\end{equation}
\end{theorem}

\begin{proof}
Let $\delta_S \in \R^{2^8-1}$ be the unit vector at subset $S$. We construct six explicit linear representations over $\F_7^4$ whose rank functions are precisely $V + \delta_{AB}$, $V + \delta_{AC}$, $V + \delta_{AD}$, $V + \delta_{BC}$, $V + \delta_{BD}$, and $V - \delta_{CD}$. Evaluating the eight columns of each matrix on a uniform vector in $\F_7^4$ yields an exact finite entropy vector equal to $(\log_2 7)$ times its rank function (these auxiliary distributions need satisfy no network constraints), so universal validity of $F$ implies $F(V + \delta_S) = -m + f_S \ge 0$ for $S \in \{AB,AC,AD,BC,BD\}$ and $F(V - \delta_{CD}) = -m - f_{CD} \ge 0$.

Let $e, f, g, h_0$ be the standard basis of $\F_7^4$, and assign to each canonical pair two columns $u + t v$ for the values $t \in \{p,q\}$ in Table~\ref{tab:f7-reps}. Swapping $A \leftrightarrow B$, $C \leftrightarrow D$, or both in row~2 covers $V+\delta_{BC}$, $V+\delta_{AD}$, and $V+\delta_{BD}$. In rows~1--2, the pair planes meet in the prescribed pattern, columns from distinct other pairs are pairwise independent modulo any repeated pair's plane, and every transversal $(t_A, t_B, t_C, t_D)$ is independent because $t_A t_D \neq t_B t_C$ (row~1) and $t_C/t_A + 1/t_B + t_C/t_D \neq 0 \pmod 7$ (row~2) across all $16$ combinations. In row~3 ($V - \delta_{CD}$), all four planes share $e$, any three directions modulo $e$ are independent, and $t_A + t_B + t_C \in \{0,1,2,3\}$ never equals $t_D \in \{4,5\} \pmod 7$. All $256$ subset ranks for all six tables are also verified directly by \texttt{companion/\allowbreak all-views/\allowbreak corners.py}.
\end{proof}

\begin{table}[htbp]
\centering
\caption{Explicit $\F_7^4$ linear representations proving Theorem~\ref{thm:six-coeff}. Each slot $(u,v)[p,q]$ assigns the two columns $u+pv, u+qv \in \F_7^4$ to the two elements of that canonical pair, with standard basis $e,f,g,h_0$.}
\label{tab:f7-reps}
\small
\begin{tabular}{@{} l l l l l @{}}
\toprule
Rank table & $A = (c,y)$ & $B = (b,x)$ & $C = (d,z)$ & $D = (a,w)$ \\
\midrule
$V + \delta_{AB}$ & $(e,f)[2,5]$ & $(g,h_0)[4,3]$ & $(e,g)[6,1]$ & $(f,h_0)[1,3]$ \\
$V + \delta_{AC}$ & $(e,f)[4,2]$ & $(e,g)[1,3]$ & $(g,f+h_0)[5,1]$ & $(e,h_0)[1,6]$ \\
$V - \delta_{CD}$ & $(f,e)[0,1]$ & $(g,e)[0,1]$ & $(h_0,e)[0,1]$ & $(f+g+h_0,e)[4,5]$ \\
\bottomrule
\end{tabular}
\end{table}

\subsection{Covering Proof of \texorpdfstring{$\Kall = \Kstar = \min_F K(F)$}{Kall = K* = min K(F)} and Five-Group Classification}
\label{sec:all-views-proof}

Notice that the four-way equality below separates two distinct statements: first, \emph{one grouping} $(A,B,C,D)$ is as strong as all four-tuple groupings ($\Kall = \Kstar$, proved below by the pyramid extension and covering count); second, on that canonical grouping, \emph{one inequality} attains the optimum and finite distributions approach it ($\Kstar = \min_F K(F) = \Kfin$, already proved in Theorem~\ref{thm:duality}).

\begin{theorem}[One grouping suffices]
\label{thm:all-views}
On the eight-variable Shannon relaxation $\calP(N_V)$,
\begin{equation}
\label{eq:all-views}
\Kall \;=\; \Kstar \;=\; \min_F K(F) \;=\; \Kfin,
\end{equation}
where the minimum is over single universally valid real-coefficient inequalities $F$ on $(A,B,C,D)$. Moreover:
\begin{enumerate}[label=\textup{(\roman*)},leftmargin=*,nosep]
\item For any subfamily $\mathcal{F}$ of valid four-variable inequalities, imposing $\mathcal{F}$ across all four-tuple groupings gives the exact same maximum rate as imposing $\mathcal{F}$ in all $24$ orderings on the canonical grouping $(A,B,C,D)$.
\item Adjoining all universally valid inequalities of arbitrary arity that either use a nonempty common conditioning set or miss any of the six sign conditions~\eqref{eq:six-coeff} leaves the optimal rate unchanged at $\Kstar$.
\end{enumerate}
\end{theorem}

\begin{proof}
For any subfamily $\mathcal{F}$ (taking $\mathcal{F}$ to be all valid four-variable rows for the main claim), write $K_{\mathrm{all}}(\mathcal{F}) \le K_*(\mathcal{F})$ for the all-groupings and canonical-grouping (all $24$ orderings) optima. For the reverse inequality, let $\rho \in [5/6, K_*(\mathcal{F})]$ and let $q = Q(\rho, (1-\rho)x, (1-\rho)y)$ be a canonical profile satisfying every row of $\mathcal{F}$ in all $24$ orderings (supplied by Theorem~\ref{thm:square}). Consider the eight-variable pyramid extension $h = h(\rho, x, y) \in \calP(N_V)$ from~\eqref{eq:square-mixture}. Because every base corner $L_{ij}$ is realized by an actual binary linear network code (Lemma~\ref{lem:corner-codes}), every universally valid homogeneous linear inequality $F$ of any arity satisfies $F(L_{ij}) \ge 0$. Any valid row $F$ violating $h$ must therefore satisfy $F(V) = -m < 0$, and hence by Theorem~\ref{thm:six-coeff} all six pair unions $AB, AC, AD, BC, BD, CD$ must appear with nonzero coefficients in the unmerged expansion of $F$.

If $F$ uses a nonempty common conditioning tuple $S_0 \neq \varnothing$, every nonempty subset in its expansion contains $S_0$, contradicting $AB \cap CD = \varnothing$. Suppose instead that $F$ is applied without conditioning to $r$ input groups $S_1, \dots, S_r$, so each of the six pair unions is a union of some subcollection of $\{S_1, \dots, S_r\}$. Call a canonical pair $P \in \{A,B,C,D\}$ \emph{covered} if the input groups contained entirely inside $P$ cover both elements of $P$, and let $d \in \{0,1,2,3,4\}$ be the number of uncovered pairs. Each of the $4-d$ covered pairs contains at least one nonempty input group. On the complete graph $K_4$ on $\{A,B,C,D\}$, there are $6 - \binom{4-d}{2}$ edges incident with at least one uncovered pair; forming the union $P \cup P'$ of each such edge requires at least one input group meeting both $P$ and $P'$ and contained in $P \cup P'$, and such a group can serve only that edge. Hence
\begin{equation}
\label{eq:covering-bound}
r \;\ge\; (4 - d) + 6 - \binom{4-d}{2}.
\end{equation}
For $d = 1, 2, 3, 4$, the right-hand side of~\eqref{eq:covering-bound} evaluates to $6, 7, 7, 6$, respectively.

Consequently, whenever $r \le 5$, we must have $d = 0$: every canonical pair is covered by input groups contained inside it. When $r = 4$, each covered pair uses one input group, forcing $\{S_1, S_2, S_3, S_4\} = \{A, B, C, D\}$ up to permutation. Thus every non-canonical four-group row, and every row of arbitrary arity with nonempty common conditioning or missing any sign in~\eqref{eq:six-coeff}, is nonnegative on $V$ and every $L_{ij}$, hence nonnegative on $h(\rho,x,y)$. Meanwhile, every canonical row in $\mathcal{F}$ holds on $h(\rho,x,y)$ because $\pi_{\mathrm{can}}(h(\rho,x,y)) = q$. Thus $K_{\mathrm{all}}(\mathcal{F}) = K_*(\mathcal{F})$, proving~(i), (ii), and, together with Theorem~\ref{thm:duality}, the chain~\eqref{eq:all-views}.
\end{proof}

\begin{corollary}[Five-group classification and screening test]
\label{cor:five-group}
Suppose the canonical projection of the pyramid extension $h(\rho, x, y)$ in~\eqref{eq:square-mixture} satisfies every valid canonical four-group inequality. If a valid five-group inequality excludes $h(\rho, x, y)$, then one can exclude it using one of the following two families, allowing permutation and substitution of tuples:
\begin{enumerate}[label=\textup{(\roman*)},leftmargin=*,nosep]
\item \emph{Shape 1 (pair split):} split one canonical pair into its two singletons and keep the other three pairs intact ($4$ choices);
\item \emph{Shape 2 (canonical plus extra subset):} keep all four canonical pairs $(A,B,C,D)$ and add one subset $T \subseteq \{a,b,c,d,w,x,y,z\}$ meeting at least two canonical pairs in exactly one element each ($256 - 2^4 - 4\cdot 2\cdot 2^3 = 176$ choices).
\end{enumerate}
Moreover, a globally valid row $F$ with $F(V) = -m < 0$ excludes $h(\rho,x,y)$ if and only if
\begin{equation}
\label{eq:screen-ineq}
(6\rho-5)\,m \;>\; 6(1-\rho)\sum_{i,j=0}^1 p_i(x) p_j(y)\, F(L_{ij}).
\end{equation}
In particular, at $\rho = 28/31$ and $(x,y)=(0,0)$, excluding the binary-code completion $h_{\mathrm{bench}} := \frac{18}{31}L_{00} + \frac{13}{31}V$ requires $13m > 18 F(L_{00})$.
\end{corollary}

\begin{proof}
Because $h(\rho,x,y)$ satisfies every valid canonical four-group inequality, any five-group cut excluding it must have $F(V) < 0$ and cannot use a nonempty conditioning set. By~\eqref{eq:covering-bound}, $r = 5$ forces $d = 0$, so every canonical pair is covered by input groups contained inside it. Either one pair is covered by its two singletons (Shape~1), or all four pairs appear intact and the fifth group is an extra subset $T$. If $T$ is a union of intact pairs, then substituting tuples turns the five-group inequality into a valid four-group inequality on $(A,B,C,D)$, which cannot exclude $h(\rho,x,y)$ by hypothesis; if $T$ splits only one canonical pair $P$, then $T$ is a union of one singleton from $P$ and some subset of the other three intact pairs, so substituting tuples produces an equally strong valid five-group inequality in Shape~1. What remains is Shape~2. Evaluating~\eqref{eq:square-mixture} yields~\eqref{eq:screen-ineq}.
\end{proof}

\begin{remark}[Closure reduction to $76$ Shape-2 classes and legacy endpoint trap]
\label{rem:76-classes}
For testing the constructed pyramid extensions $h(\rho,x,y)$, we may replace any subset $S$ by its closure on a strictly positive mixture of the five witness tables $\{V, L_{00}, L_{10}, L_{01}, L_{11}\}$: a zero entropy increment on a strictly positive mixture vanishes on all five constituents and hence throughout their convex hull. Among the $176$ Shape-2 subsets, the nine network dependencies~\eqref{eq:dfz-deps} alone produce $125$ distinct closures; on the positive five-table mixture they collapse to $82$ distinct closures, of which $6$ coincide with closures already occurring among simpler subsets outside the $176$, leaving exactly $76$ additional Shape-2 classes (verified in \texttt{companion/\allowbreak all-views/\allowbreak closures.py}). Separately, \texttt{views.py} checks all $256^4$ ordered quadruples on $V$ in exact byte-packed integer arithmetic, confirming that $(bx, cy;\allowbreak aw, dz)$ and its within-pair swaps are the unique Ingleton violations on $V$, whereas a naive LP rate-$1$ table (\texttt{legacy-1-1.json}) shares the same fifteen grouped entries yet carries an extraneous violation at $(bx, cy;\allowbreak w, dz)$.
\end{remark}

\section{Explicit Finite Obstructions Beyond \texorpdfstring{$7/8$}{7/8} and Strictly Above \texorpdfstring{$22/25$}{22/25}}
\label{sec:obstruction}

Theorem~\ref{thm:all-views} reduces every four-variable inequality across every grouping to the single number $\Kstar = \Kfin$. We now bound $\Kstar$ from below in two steps: first an elementary $4 \times 4$ grid construction at $\rho = 7/8$ that demonstrates concretely how the common-bit flag budget achieves exact finite realization, and then a Mat\'u\v{s}--Csirmaz-transformed witness proving the strict obstruction $\Kstar > 22/25$.

\subsection{An Elementary \texorpdfstring{$4\times 4$}{4x4} Grid Witness at \texorpdfstring{$7/8$}{7/8}}
\label{sec:grid-floor}

For any nonnegative integer matrix $W = (W_{ij})$ ($0 \le i < m_1$, $0 \le j < m_2$) with positive total mass $S_W = \sum_{i,j} W_{ij}$ and integer shift $\sigma \in \{0,1\}$, define $(C,D)$ by $\Pr[C = i+\sigma,\ D = j] = W_{ij}/S_W$. Put $d = C - D$, define
\[
f(d) \;:=\; \begin{cases}
d - \mathbf{1}_{2 \mid d} & \text{if } d > 0 \quad(\text{largest positive odd integer }\le d), \\
2\lfloor -d/2 \rfloor & \text{if } d \le 0 \quad(\text{largest even integer }\le -d),
\end{cases}
\]
and set $A = f(d)$, $B = f(-d)$. Whenever $d \neq 0$, $A + B = 2|d| - 1$ and the odd coordinate gives the sign of $d$; for $d = 0$, $(A,B) = (0,0)$. Thus $(A,B)$ determines $d = C-D$, so $CD$ and every triple among $\{A,B,C,D\}$ determine the full outcome, placing the entropy vector in $\calV$.

\begin{theorem}[Elementary grid obstruction at $7/8$]
\label{thm:grid-floor}
On the symmetric line $s = t = 0$, the canonical profile $Q(7/8, 0, 0)$ is the exact entropy vector of four finite random variables (constructed explicitly without invoking abstract existence lemmas). Consequently, $\Kall = \Kstar = \Kfin \ge 7/8 = 0.875$.
\end{theorem}

\begin{proof}
Take $\sigma = 0$ and the symmetric $4 \times 4$ integer matrix of total mass $254$ ($15$ nonzero outcomes):
\[
W_4 \;=\; \begin{pmatrix}
1 & 7 & 22 & 15 \\
7 & 39 & 42 & 10 \\
22 & 42 & 18 & 2 \\
15 & 10 & 2 & 0
\end{pmatrix}.
\]
Let $v \in \calV$ be the arithmetic mean of the entropy vectors of $(A,B,C,D)$ and $(B,A,D,C)$ (averaging entropy vectors, not probability laws). Writing $\alpha,\beta,\gamma,\phi,\lambda,\mu$ for the entries of $v$ on $A,AB,C,CD,AC,AD$ respectively, set $J_0 = \lambda + \mu - \gamma - \phi$, $G_0 = 2\alpha - \beta - 2\gamma + \phi - 2J_0$, and $q_0 = (6\rho - 5)/G_0$ at $\rho = 7/8$. Letting $X,Y$ be independent fair bits and $Z = X \oplus Y$, direct substitution using $q_0 G_0 = 6\rho - 5$ expresses $Q(\rho,0,0)$ as $q_0 v$ plus seven elementary binary-tuple entropy vectors:
\begin{align*}
Q(\rho,0,0) \;=\;& q_0 v
+ \tfrac{1}{2}\bigl(2\rho-1 - q_0(\phi-\beta)\bigr)\Bigl(H(0,X,Y,Z) + H(X,0,Y,Z)\Bigr) \\
&+ (2-2\rho - q_0 J_0)\Bigl(H(X,X,0,X) + H(X,X,X,0)\Bigr) \\
&+ \bigl(2-2\rho - q_0(2\gamma-\phi)\bigr)\,H(X,X,X,X) \\
&+ \bigl(2-2\rho - q_0(\beta+\mu-\alpha-\phi)\bigr)\,H(X,Y,X,Y) \\
&+ \bigl(1-\rho - q_0(\beta+\lambda-\alpha-\phi)\bigr)\,H(X,Y,Y,X).
\end{align*}
Let $w_{\mathrm{bit}} := 2 - 2\rho - q_0(2\gamma-\phi)$ be the coefficient of the common bit $(X,X,X,X)$. Splitting $q_0 v$ into its two symmetrized terms (weight $q_0/2$ each) leaves eight finite-law terms besides the common bit. Using power-of-two reduction and the odd-series rational outward enclosure of $\ln((1+z)/(1-z))$ through degree $63$ (verified in exact rational arithmetic in \texttt{companion/\allowbreak all-views/\allowbreak higher.py}), all eight weights lie strictly in $(0,1)$ and $10^{-10} < w_{\mathrm{bit}} < 1$.

To pay for the non-integer weights explicitly, set $M = 2^{48}$. For each of the eight terms of weight $t_r \in (0,1)$, draw an independent Bernoulli flag of mean $t_r/M$, reveal the flag to all four variables, and if the flag is $1$ output $M$ independent draws of that tuple (otherwise a fixed dummy value). Each term contributes $t_r H(S) + h_2(t_r/M)$ to every nonempty subset $S$, and the total flag entropy across all eight terms obeys
\[
\sum_{r=1}^8 h_2(t_r / M) \;\le\; 8\, h_2(2^{-48}) \;\le\; 8 \cdot 50 \cdot 2^{-48} \;<\; 10^{-10} \;<\; w_{\mathrm{bit}}.
\]
Appending one independent biased common bit of entropy $w_{\mathrm{bit}} - \sum_{r=1}^8 h_2(t_r/M) \in (0,1)$ produces an explicit finite joint distribution whose entropy vector equals $Q(7/8, 0, 0)$ identically.
\end{proof}

\begin{remark}[Stronger grid witnesses along $s=t=0$ and at $s > 0$]
\label{rem:grid-stronger}
The same explicit flag construction on a shifted $5 \times 5$ matrix $W_5$ ($\sigma = 1$, total mass $10^9$) certifies $Q(\rho,0,0) \in \Gamma_4^*$ at $\rho = 10944531/12500000 = 0.87556248$ (\texttt{higher.py}). Our numerical searches along $s = t = 0$ reached approximately $0.875575$. Allowing $s > 0$ gave a certified direct grid witness (a single unaveraged $5 \times 5$ table of mass $9{,}999$ at $s = 447/5000$, $t = 0$) at $\rho = 548/625 = 0.8768$ (\texttt{square.py} and \texttt{tilt.py}).
\end{remark}

\subsection{Strict Obstruction \texorpdfstring{$\Kstar > 22/25$}{K* > 22/25} via Mat\'u\v{s}--Csirmaz Maps}
\label{sec:floor22}

Combining $s > 0$ with the almost-entropic projections of Mat\'u\v{s} and Csirmaz~\cite{MatusCsirmaz16} pushes the four-group obstruction strictly past $22/25 = 0.88$.

\begin{theorem}[Strict $22/25$ obstruction for all four-group inequalities]
\label{thm:floor22}
On the eight-variable Shannon relaxation $\calP(N_V)$, the canonical profile $Q(22/25, 12267/200000, 0)$ lies in $\Gamma_4^*$, and in fact
\begin{equation}
\label{eq:strict-22-25}
\frac{22}{25} \;<\; \Kall \;=\; \Kstar \;=\; \Kfin \;\le\; \frac{28}{31}.
\end{equation}
Within $\calP(N_V)$, all valid four-variable homogeneous linear information inequalities across all groupings therefore leave strictly more than
\[
\frac{22/25 - 5/6}{28/31 - 5/6} \;=\; \frac{217}{325} \;\approx\; 66.77\%
\]
of the interval $[5/6, 28/31]$ inaccessible, and any bound $\le 22/25$ requires at least one inequality involving five or more groups.
\end{theorem}

\begin{proof}
Recall from Section~\ref{sec:duality} the tight-part operator $T$ and the map $B_A$; define $B_B$ symmetrically for $B$, and let $A_D$ subtract $I(C;D)$ from $H(D)$ alone. By Mat\'u\v{s} and Csirmaz~\cite[Theorem~1, Lemma~7, and proof of Theorem~4]{MatusCsirmaz16}, for any finite entropy vector $v \in \Gamma_4^*$ with $G(v) > 0$, each of $B_A T v$, $B_B T v$, and $A_D B_A T v$ lies in $\calV \cap \overline{\Gamma}_4^*$ and preserves $G$.

Take as input the single $76$-cell distribution on $\{0,1,2,3\}^4$ of total integer mass $1{,}000{,}003$ archived in \texttt{companion/\allowbreak all-views/\allowbreak floor22.json}, with entropy vector $v \in \Gamma_4^*$. Form a convex combination of its three transformed entropy vectors and rescale by the positive factor $1/G(v)$:
\[
p \;:=\; \frac{1}{G(v)}\left(\frac{7543}{100000}\, B_A T v + \frac{63772}{100000}\, B_B T v + \frac{28685}{100000}\, A_D B_A T v\right).
\]
Since $\overline{\Gamma}_4^*$ is a convex cone and $G(v) > 0$, we have $p \in \calV \cap \overline{\Gamma}_4^*$ with $G(p) = 1$. Evaluate the nine residuals~\eqref{eq:nine-residuals} at $q = Q(22/25, 12267/200000, 0)$ (where $G(q) = 7/25 > 0$ and $0 < s = 12267/200000 < 3/25 = 1 - 22/25$). The exact outward rational-logarithm verifier \texttt{companion/\allowbreak all-views/\allowbreak floor22.py} certifies $G(v) > 0$ and proves lower bounds on all nine residuals $w_1, \dots, w_9$:
\[
10^{-9}\,(11155,\; 26290,\; 14489,\; 12950,\; 18878,\; 11854,\; 21010,\; 10922,\; 10538),
\]
every coordinate of which exceeds $10^{-5}$. Notice that the $76$-cell distribution is merely the input to the transformations, not itself a realization of $q$; exact finite realization $q \in \Gamma_4^*$ follows from Lemma~\ref{lem:strict-slack}. Finally, because all nine residuals are strictly positive and $0 < s < 1 - 22/25$, holding $p$, $s$, and $t=0$ fixed and increasing $\rho$ slightly above $22/25$ preserves $0 < s < 1-\rho$ and keeps all nine residuals strictly positive by continuity, yielding $Q(\rho, s, 0) \in \Gamma_4^*$ for some $\rho > 22/25$. For the upper bound, \eqref{eq:four-var-swapped} is universally valid by Theorem~\ref{thm:four-var} and has single-row bound $28/31$ by~\eqref{eq:square-opt} (see the table in Remark~\ref{rem:dfz180}), so $\Kstar \le 28/31$. Together with Theorem~\ref{thm:all-views}, this proves~\eqref{eq:strict-22-25}.
\end{proof}

\begin{remark}[Discovery provenance]
This witness grew out of an eight-distribution Mat\'u\v{s}--Csirmaz witness found by Claude Opus~5.6 (\texttt{opus45.json}), which \texttt{floor22.py} independently certifies at $\rho = 0.87998468$, $s = 0.06250875$ (all nine residuals $> 4.8 \times 10^{-8}$), before being distilled into the single $76$-cell input above to clear $22/25 = 0.88$ strictly.
\end{remark}

\section{Computational Exploration Beyond Four Groups (\texorpdfstring{$\le 11$}{<= 11} Variables)}
\label{sec:search}

Can a five-group or ungrouped copy program already push the eight-variable V\'amos LP below $28/31$? Before summarizing our search, one instructive false lead illustrates why the full eight-variable LP matters, and specifically the binary-code completion $h_{\mathrm{bench}} = \frac{18}{31}L_{00} + \frac{13}{31}V$.

\subsection{The \texorpdfstring{$9/10$}{9/10} False Lead and the \texorpdfstring{$L_{00} + V$}{L00 + V} Benchmark}

At $\rho = 28/31$ (the baseline $\calP(N_V)$ plus~\eqref{eq:four-var-swapped}), $114$ of the $255$ subset entropies are uniquely pinned (including all eight singletons and all fifteen canonical entries $Q(28/31, 0, 0)$), while $141$ subset entropies retain positive slack (affine face dimension $\ge 39$), including eleven ungrouped pairs such as $H(c,w) \in [56/31, 59/31]$. When we split canonical pairs inside \texttt{B2\_11} to form $11$-variable ungrouped copy programs, three programs cut a generic LP completion (\texttt{ray1}, built from an LP rate-$5/6$ table with tighter pair entropies $H(wx)=9/6$ and $H(yz)=8/6$) sharply down to $9/10 = 0.90$, and all three passed concrete probability-tensor checks to $\le 2.2 \times 10^{-15}$. Yet on the full eight-variable LP, all three stayed at $28/31$, even when stacked simultaneously. The reason is that the binary-code completion $h_{\mathrm{bench}} = \frac{18}{31}L_{00} + \frac{13}{31}V$ (where $H(wx)=11/6$ and $H(yz)=12/6$ on $L_{00}$) survived all three programs (giving $19/21$ on two of them and $75/83 \approx 0.903614$ on the third).

This experience separates two screening questions:
\begin{itemize}[leftmargin=*,nosep]
\item \emph{Beating the $28/31$ baseline:} Any new inequality or copy program that lowers the full-LP bound below $28/31$ must exclude the specific completion $h_{\mathrm{bench}}$, i.e.\ satisfy $13m > 18 F(L_{00})$ (Corollary~\ref{cor:five-group}).
\item \emph{Beating $\Kstar$:} Because $h_{\mathrm{bench}}$ is only one completion at $28/31$, surpassing $\Kstar$ also requires excluding all surviving optimal four-group profiles (and different inequalities may perform those two roles; moreover, Shapes~1 and~2 in Corollary~\ref{cor:five-group} classify five-group cuts rather than unrestricted higher-arity programs).
\end{itemize}

\subsection{Search Catalogue Through Eleven Variables}

Consistent with Theorem~\ref{thm:all-views}, an empirical cutting-plane oracle imposing Ingleton's inequality on every ungrouped $4$-tuple across all $255$ subsets (excluding only $\{A,B,C,D\}$) converges in five rounds ($257$ cuts) at $\rho = 28/31$ with zero remaining ungrouped Ingleton violations. Likewise, applying the five-variable non-Shannon inequality of Makarychev, Makarychev, Romashchenko, and Vereshchagin~\cite{MMRV02} across all groupings yields only $10/11$ alone and adds nothing to $28/31$.

Table~\ref{tab:ungrouped} summarizes $1{,}958$ HiGHS LP evaluations ($10^{-9}$ primal/dual tolerances) across $9$--$11$ variables. We calibrated the shared LP core on pure Shannon ($1$), canonical Ingleton ($5/6$), and the baseline plus~\eqref{eq:four-var-swapped} ($28/31$). A rate below $5/6$, or below $22/25$ using at most four groups, would have signaled an error; none occurred. No tested program improved the full-LP bound below $28/31$.

\begin{table}[htbp]
\centering
\caption{Catalogue of $1{,}958$ ungrouped and mixed copy LP runs tested against the V\'amos baseline $\rho = 28/31$ (computational evidence within searched $\le 11$-variable families; see \texttt{companion/\allowbreak ungrouped-search/\allowbreak SUMMARY.md}).}
\label{tab:ungrouped}
\small
\begin{tabular}{@{} >{\raggedright\arraybackslash}p{0.27\textwidth} >{\raggedright\arraybackslash}p{0.35\textwidth} >{\raggedright\arraybackslash}p{0.19\textwidth} >{\raggedright\arraybackslash}p{0.10\textwidth} @{}}
\toprule
Search stage & Scope (full LP vs.\ ray screen) & Best observed $\rho$ & Full-LP gain? \\
\midrule
$9$-var exhaustive & $802$ non-deterministic single-var copies $r=x:Z$ ($|Z|=1\dots 6$), full LP & $28/31$ (all $802$) & No \\
$9$-var + $524$ NS cuts & $26$ single/pair $9$-var copies + cutting-plane $524$ known $4$-var NS cuts, full LP & $28/31$ (all $26$) & No \\
$10$-var pilot \& pair scan & $34$ full-LP pair-clones ($H(cw)$ intact) + $721$ $10$-var $1$-step pair clones, ray screen & $28/31$ full LP; $10/11$ on rays & No \\
Mixed basis \& multi-block & $21$ split-\texttt{B2\_11} + $8$ multi-block coupled full LPs + $28$ $8$-var chains (ray screen) & $28/31$ full LP & No \\
$11$-var split \texttt{B2\_11} & $60$ $11$-var pair-split mutations across rays and full LP & $9/10$ on \texttt{ray1}; $75/83$ on $L_{00}+V$; $28/31$ full & No \\
$L_{00}+V$ targeted splits & $46$ $11$-var split mutations (both orientations) screened on $L_{00}+V$ & $9$ tie $28/31$ ($<10^{-8}$); next $0.903409$ & No \\
$L_{00}+V$ Shape-2 $T$'s & $152$ $10$-var runs across all $76$ $T$ classes + $60$ $11$-var runs across $10$ diverse $T$'s & $0.903766$ ($10$v); $0.903614$ ($11$v) & No \\
\bottomrule
\end{tabular}
\end{table}

This negative catalogue highlights a concrete structural tradeoff between \emph{observation arity} and \emph{copy complexity}: on four groups, \texttt{B2\_11} already uses six auxiliary variables ($10$ total) to reach $28/31$. At an $11$-variable budget, adding a fifth base observation leaves at most six auxiliary variables; in every tested mutation, trading a copy step for finer observation detail weakened the grouped backbone (in the $46$ targeted $L_{00}+V$ trials, $9$ tied $28/31$ within $10^{-8}$ and the closest strictly higher values were $0.903409$, $0.903553$, and $75/83 \approx 0.903614$). Beating $28/31$ via a five-group copy program against $L_{00}+V$ therefore appears to require either $\ge 12$ variables ($5$ base $+ \ge 7$ auxiliary) or a qualitatively new $\le 6$-auxiliary five-group copy topology.

\section{Reproducibility and Verification Artifacts}
\label{sec:repro}

All Lean~4 proofs, exact rational certificates, portable Python verifiers, and archived search scripts reside in \url{https://github.com/Aargau/vamos-capacity-28-31}:
\begin{itemize}[leftmargin=*,nosep]
\item \textbf{Lean~4.37.1 + Mathlib~v4.37.1 formalization (Theorems~\ref{thm:four-var} and~\ref{thm:vamos-capacity}):} From the repository root, run
\begin{quote}\small
\texttt{lake exe cache get \&\& lake build \&\& lake env lean AxiomAudit.lean}
\end{quote}
All proof modules build with zero warnings (outside the two intentional Palomar \texttt{sorry} placeholders in \texttt{Challenge.lean}), zero \texttt{native\_decide}, and strictly standard axioms \texttt{[propext, Classical.choice, Quot.sound]} on the four exported declarations
\begin{quote}\small
\texttt{VamosCapacity.vamos\_rate\_bound}, \texttt{VamosCapacity.vamos\_capacity\_bounds},\\
\texttt{VamosCapacity.code56}, \texttt{VamosCapacity.Inequality.vamos\_four\_var\_ineq}.
\end{quote}
\item \textbf{Portable rational certificate verifiers (Section~\ref{sec:upper}):} From the repository root (Python~3.10+ standard library only; exact \texttt{Fraction} verification, with floating-point formatting used only for display), run
\begin{quote}\small
\texttt{python -I -B certificates/verify\_all\_certificates.py}\\
\texttt{python -I -B certificates/make\_lean\_certificate.py}
\end{quote}
The first verifies calibrations $1$, $10/11$, $19/21$, the coupled $5$-aux $234/259$ and $6$-aux $28/31$ certificates, and the standalone $113$-term integer four-variable identity; the second independently replays and matches \texttt{certificates/\allowbreak lean\_\allowbreak certificate.json} and the eight Table~\ref{tab:b7} bounds.
\item \textbf{Portable all-groupings and obstruction verifiers (Sections~\ref{sec:square}--\ref{sec:obstruction}):} Inside \texttt{companion/\allowbreak all-views/} (Python~3.10+ standard library only; exact rational arithmetic and outward rational-logarithm enclosures), run
\begin{quote}\small
\texttt{python -I -B corners.py \&\& python -I -B duality.py \&\& python -I -B higher.py}\\
\texttt{python -I -B square.py \&\& python -I -B floor22.py \&\& python -I -B verify.py}\\
\texttt{python -I -B closures.py \&\& python -I -B views.py}
\end{quote}
Without arguments, \texttt{square.py} verifies the square reduction, the four-row alignment checks, and the $548/625$ witness; repeating the DFZ/Csirmaz catalogue discrepancy counts in Remark~\ref{rem:catalogue-square} requires passing a directory containing the extracted plain-text tables of~\cite{DFZ11,Csirmaz13} as its optional argument (see \texttt{companion/\allowbreak all-views/\allowbreak Prices.md}).
\item \textbf{Archived ungrouped search (Section~\ref{sec:search}):} Scripts and JSON logs are preserved in \texttt{companion/\allowbreak ungrouped-search/}; note that this directory is a historical computational archive (some scripts retain original workstation paths) rather than part of the portable proof verification path.
\end{itemize}

\section{Open Problems}
\label{sec:open}

Four concrete questions remain open:
\begin{enumerate}[leftmargin=*,nosep]
\item \emph{Exact four-group optimum $\Kstar \in (22/25, 28/31]$:} Can a stronger four-variable inequality on $(A,B,C,D)$ improve the upper bound below $28/31$ into $(22/25, 28/31)$? What is the exact value of $\Kstar$, is it rational, does an optimal canonical row $\widehat{F}_{b_*}$ admit a finite copy-lemma proof, and does $Q(\Kstar, s_*, t_*)$ itself belong to $\Gamma_4^*$?
\item \emph{Breaking $28/31$ via five-group copy programs:} Find a five-group (Shape~1 or Shape~2) or coupled ungrouped copy program, likely at $\ge 12$ variables, that excludes the binary-code benchmark $(18/31)L_{00} + (13/31)V$ and lowers the full eight-variable V\'amos LP below $28/31$.
\item \emph{Five-group obstructions:} Does an analogous collapse to finitely many groupings or a strict finite-realization floor above $5/6$ hold for five-variable inequalities on $N_V$?
\item \emph{True nonlinear coding capacity $C(N_V) \in [5/6, 28/31]$:} Close the gap between the linear-code lower bound $5/6$ and the non-Shannon upper bound $28/31$, either via $\ge 5$-variable inequalities or via a nonlinear network code beating $5/6$.
\end{enumerate}

\section*{AI Contributions}
This work was produced through an author-directed multi-model research campaign led by Justin Bronder, who set the research direction, reviewed the Lean formalization, proofs, and manuscript, and assumes full responsibility for the paper.

\begin{itemize}[leftmargin=*,nosep]
\item \textbf{Gemini Neon:} Discovered the four-step pair-clone copy program \texttt{B2\_11}, the standalone $28/31$ four-variable inequality, and the $5$-auxiliary $234/259$ certificate with exact rational verifiers; independently audited the all-groupings collapse, duality, and $22/25$ obstruction proofs and verifiers; executed the $1{,}958$-run ungrouped search catalogue through eleven variables; built the end-to-end Lean~4.37.1 formalization (\texttt{vamos-capacity-28-31}); and drafted and revised the manuscript.
\item \textbf{Claude Opus~5.6:} Independently verified the $28/31$ inequality and capacity bound (including an OpenAlex, GitHub, and Capacity Atlas priority sweep and a $19{,}000$-run distribution stress test); hardened the Lean problem statement, wrote Astra's corner code $L_{00}$ in Lean as the $5/6$ witness \texttt{code56}, and wrote the named-term certificate checker (\texttt{make\_lean\_certificate.py}); discovered the nine-outcome witness, introduced the Mat\'u\v{s}--Csirmaz maps and seed-$45$ witness, and originated the all-groupings theorem and clean rate-$1$ matroid endpoint $V$; checked the Makarychev et al.\ five-variable inequality across all groupings; diagnosed the \texttt{ray1} versus $L_{00}+V$ benchmark distinction; and reviewed and corrected the revised manuscript.
\item \textbf{GPT-6.3 Astra:} Derived the two-parameter square reduction, the four-corner binary linear codes $L_{ij}$, the $\F_7^4$ six-coefficient proof and covering proof of Theorem~\ref{thm:all-views}, the single-inequality attainment and finite-witness duality theorem (Theorem~\ref{thm:duality}), the explicit $7/8$, $0.87556248$, and $548/625$ grid witnesses, and the single $76$-cell strict $22/25$ obstruction certificate (Theorem~\ref{thm:floor22}) with stdlib rational-logarithm verifiers; cross-checked the $28/31$ certificates and Lean challenge specification; and performed a thorough editorial and technical review of the first manuscript draft (including the two opening diagrams and orientation alignment table).
\end{itemize}
On Theorem~\ref{thm:all-views}, Gemini Neon's audit is the independent verification, while Claude Opus~5.6's and GPT-6.3 Astra's checks are cross-checks.

\enlargethispage{2\baselineskip}


\begin{thebibliography}{99}

\bibitem{BeimelOrlov11}
A.~Beimel and I.~Orlov, \emph{Secret sharing and non-Shannon information inequalities}, IEEE Trans.\ Inf.\ Theory \textbf{57} (2011), no.~9, 5634--5649.

\bibitem{ChanGrant12}
T.~H.~Chan and A.~Grant, \emph{Network coding capacity regions via entropy functions}, IEEE Trans.\ Inf.\ Theory \textbf{60} (2014), no.~9, 5347--5374; \texttt{arXiv:1201.1062} (numbering follows arXiv).

\bibitem{Chang26}
J.~Chang, \emph{Improved bounds on the Ingleton score of four random variables}, \texttt{arXiv:2610.05168} (Oct.\ 2026).

\bibitem{Csirmaz13}
L.~Csirmaz, \emph{Using multiobjective optimization to map the entropy region}, Comput.\ Optim.\ Appl.\ \textbf{63} (2016), no.~1, 45--67; \texttt{arXiv:1310.4638} (2013), whose inequality list we use.

\bibitem{Csirmaz25}
L.~Csirmaz, \emph{Exploring the entropic region}, \texttt{arXiv:2509.12439} (2025).

\bibitem{DFZ07}
R.~Dougherty, C.~Freiling, and K.~Zeger, \emph{Networks, matroids, and non-Shannon information inequalities}, IEEE Trans.\ Inf.\ Theory \textbf{53} (2007), no.~6, 1949--1969, \texttt{doi:10.1109/TIT.2007.896862}.

\bibitem{DFZ11}
R.~Dougherty, C.~Freiling, and K.~Zeger, \emph{Non-Shannon information inequalities in four random variables}, \texttt{arXiv:1104.3602} (2011).

\bibitem{DFZ14}
R.~Dougherty, C.~Freiling, and K.~Zeger, \emph{Achievable rate regions for network coding}, IEEE Trans.\ Inf.\ Theory \textbf{61} (2015), no.~5, 2488--2509; \texttt{arXiv:1311.4601} (numbering follows arXiv).

\bibitem{Eriksson26}
L.~Eriksson, \emph{A 4-variable non-Shannon inequality from a 9-variable copy program, binary vector-linear codes, and tighter capacity bounds for Sun--Jafar index coding}, Zenodo, \texttt{doi:10.5281/zenodo.25233891} (Dec.\ 2026).

\bibitem{Hoogendijk26}
T.~Hoogendijk, \emph{The four-slope Katz--Tao constant is below $7/4$}, Palomar Registry \texttt{PALOMAR-2026-12-25-000012} (2026), \url{https://github.com/TomaszHoogendijk/palomar-proofs}.

\bibitem{Li26}
Y.~Li, \emph{An exact variable hierarchy for information and linear rank inequalities}, Hexagon preprint \texttt{2612.13198v1} (Dec.\ 2026).

\bibitem{MMRV02}
K.~Makarychev, Y.~Makarychev, A.~Romashchenko, and N.~Vereshchagin, \emph{A new class of non-Shannon-type inequalities for entropies}, Commun.\ Inf.\ Syst.\ \textbf{2} (2002), no.~2, 147--166.

\bibitem{MartinPadroYang13}
S.~Mart\'{\i}n, C.~Padr\'o, and A.~Yang, \emph{Secret sharing, rank inequalities and information inequalities}, in \emph{Advances in Cryptology, CRYPTO 2013, Part~II}, LNCS 8043, pp.~277--288, Springer, 2013.

\bibitem{Matus07}
F.~Mat\'u\v{s}, \emph{Infinitely many information inequalities}, in \emph{Proc.\ IEEE Int.\ Symp.\ Inf.\ Theory (ISIT 2007)}, pp.~41--44, 2007.

\bibitem{MatusCsirmaz16}
F.~Mat\'u\v{s} and L.~Csirmaz, \emph{Entropy region and convolution}, IEEE Trans.\ Inf.\ Theory \textbf{62} (2016), no.~11, 6007--6018; \texttt{arXiv:1310.5957}.

\bibitem{MatusStudeny95}
F.~Mat\'u\v{s} and M.~Studen\'y, \emph{Conditional independences among four random variables~I}, Combin.\ Probab.\ Comput.\ \textbf{4} (1995), no.~3, 269--278.

\bibitem{NelsonVanDerPol17}
P.~Nelson and J.~van der Pol, \emph{Doubly exponentially many Ingleton matroids}, SIAM J.\ Discrete Math.\ (2018), \texttt{doi:10.1137/17M1160094}.

\bibitem{Peng26}
X.~Peng, \emph{Perfect secret sharing at the almost-entropic optimum}, Hexagon preprint \texttt{2612.02757v1} (Dec.\ 2026).

\bibitem{PengWu26}
Q.~Peng and P.~Wu, \emph{Linear proof ceilings for bounded-arity and fixed-depth copy-lemma relaxations in secret sharing}, Hexagon preprint \texttt{2612.00562v1} (Dec.\ 2026).

\bibitem{Williamson26}
C.~Williamson, \emph{A linear barrier for bounded-arity information inequalities}, Lean~4 formalization, \url{https://github.com/cw-maths/bounded-arity-secret-sharing} (commit \texttt{5cfacda}, 2026).

\bibitem{ZY98}
Z.~Zhang and R.~W.~Yeung, \emph{On characterization of entropy function via information inequalities}, IEEE Trans.\ Inf.\ Theory \textbf{44} (1998), no.~4, 1440--1452.

\end{thebibliography}
\end{document}